\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{booktabs,microtype,xcolor,titlesec,fancyhdr,needspace}
\definecolor{ink}{HTML}{163F6C}
\definecolor{teal}{HTML}{116C70}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  pdfauthor={Zikang Dong, Shengbo Zhao},
  pdftitle={Large values of the Riemann zeta function at shifted zeros}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\dA}{\,\mathrm dA}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\bb}{\mathcal B}
\newcommand{\ddc}{\mathcal D}
\newcommand{\ff}{\mathcal F}
\newcommand{\pp}{\mathcal P}
\newcommand{\ssset}{\mathcal S}
\newcommand{\one}{\mathbf 1}
\newcommand{\Z}{\frac{\zeta'}{\zeta}}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathcal R}
\newcommand{\sw}{\sum_{\gamma}^{W}}
\newcommand{\E}{\mathbb E}
\newcommand{\head}[1]{\par\medskip\noindent\textit{#1.}\enspace}
\newcommand{\sg}{\epsilon}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\rule{\linewidth}{.7pt}}\par\vspace{12pt}
{\LARGE\bfseries\color{ink} Large values of the Riemann zeta function\\[5pt]
at shifted zeros}\par
\vspace{12pt}
{\large\color{ink}Zikang Dong and Shengbo Zhao}\par\vspace{6pt}
{\small 18 December 2026 \quad (revised 30 December 2026)}\par\vspace{4pt}
{\color{ink}\rule{.19\linewidth}{.55pt}}
\end{center}
\begin{abstract}
Let $V=\log T$, $L=\log V$ and $Y=\sqrt{V/L}$.
Assume the Riemann hypothesis for $\zeta$. For fixed $M>0$ and
each real $0<|\delta|\le MT$, we prove
\[
 |\zeta(\tfrac12+i(\gamma+\delta))|
 \ge \min(1,V|\delta|)\exp\!\left(
  \vartheta\sqrt{\frac{(2\log2)V}{L-\log L}}-O_M(Y/L)\right)
\]
with $\vartheta=2/5$ at no fewer than
$T\exp(-\vartheta^2(2/\log2-2)V/L)$ distinct ordinates
$\gamma\in(T,2T)$ of zeros. For $0<|\delta|\le T^{1/4}$ we obtain
$\vartheta=3/5$. Under the generalized Riemann hypothesis for Dirichlet
$L$-functions we obtain $\vartheta=1$ throughout $0<|\delta|\le MT$.
For each shift the same ordinates give simultaneous derivative bounds
with prefactor $V^j$ for $1\le j\le Y/L$. In each case one set of
simple zeros works for $|\delta|\le V^{-3}$, including zero for
derivatives. Under GRH we also give counts at prescribed levels.
The RH proof groups residues by primitive character and uses a weighted
large sieve. Under joint height and support constraints we obtain an
unconditional two-term asymptotic for the logarithm of the supremum of
the associated quadratic form.
\end{abstract}
\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
11M06, 11M26.\par
\smallskip
\noindent\textbf{Keywords.} Riemann zeta function, zeros, resonance method,
Dirichlet characters, zero density, large sieve.
\medskip
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}
\subsection{Large values at prescribed displacements}
Let $\rho$ run over the nontrivial zeros of $\zeta(s)$.
We write RH for the Riemann hypothesis for $\zeta$ and GRH for the
generalized Riemann hypothesis for all Dirichlet $L$-functions, including
$\zeta$. Under either hypothesis we write $\rho=\tfrac12+i\gamma$.
The finite theorem in Section~\ref{sec:entropy} is unconditional.
All logarithms are natural. Throughout we write
\[
 V=\log T,\qquad L=\log V,\qquad \ell=L-\log L,\qquad Y=\sqrt{V/L}.
\]
The two constants in the main theorem are
\[
 C_*=\sqrt{2\log2},\qquad d_*=\frac{2}{\log2}-2=0.88539008\ldots .
\]
Sums over zeros include multiplicity, implicitly or through an explicit
factor. Counts of distinct ordinates ignore multiplicity.

A large value at a point of $[T,2T]$ need not survive at a prescribed
distance from a zero. This constraint is most visible when the
displacement $\delta$ is much smaller than the mean spacing. For each
fixed zero the quotient $\zeta(\rho+i\delta)/(i\delta)$ tends to
$\zeta'(\rho)$, but a lower bound for a derivative at a selected zero
does not control the Taylor remainder uniformly as the height grows.
We study the values at the same real displacement from each of the
zeros in a dyadic interval.

Shifts $\delta$ are real and derivative orders $j$ are nonnegative integers.
In simultaneous bounds we write $\zeta^{(0)}=\zeta$ and omit $j=0$ at $\delta=0$.

\begin{theorem}\label{th:main}
Fix $M>0$ and $D\ge0$. Choose one row of the following table and
assume the indicated hypothesis.
\begin{center}\normalfont
\begin{tabular}{@{}cllccc@{}}
\toprule
Case & Hypothesis & Shift range & $\vartheta$ & $\vartheta C_*$ & $\vartheta^2d_*$\\
\midrule
A & RH & $|\delta|\le MT$ & $2/5$ & $0.470964\ldots$ & $0.141662\ldots$\\
B & RH & $|\delta|\le T^{1/4}$ & $3/5$ & $0.706446\ldots$ & $0.318740\ldots$\\
G & GRH & $|\delta|\le MT$ & $1$ & $1.177410\ldots$ & $0.885390\ldots$\\
\bottomrule
\end{tabular}
\end{center}
For all sufficiently large $T$ and each real shift in that row, at least
\begin{equation}\label{eq:enhanced}
 T\exp\!\left(-\vartheta^2d_*\frac{V}{L}+D\frac{V}{L^{3/2}}\right)
\end{equation}
distinct ordinates $\gamma\in(T,2T)$ of zeros satisfy, simultaneously,
\begin{equation}\label{eq:main}
 |\zeta^{(j)}(\rho+i\delta)|
 \ge \exp\!\left(\vartheta C_*\sqrt{V/\ell}-O_{M,D}(Y/L)\right)
 \begin{cases}
  \min\{1,V|\delta|\},& j=0,\\
  V^j,&1\le j\le Y/L .
 \end{cases}
\end{equation}
The implied constant is uniform in $\delta$ and $j$.
In each row one set of simple zeros works for all $|\delta|\le V^{-3}$
and all the indicated orders. For other shifts the set may depend on
$\delta$ but is still independent of $j$.
\end{theorem}

For each fixed $D\ge0$ the count gains a factor $\exp(DV/L^{3/2})$
over the case $D=0$, with a $D$-dependent error in the level.
The exponent in \eqref{eq:main} is
\[
 \vartheta C_*Y+\frac{\vartheta C_*}{2}\frac{Y\log L}{L}
 +O_{M,D}(Y/L),
\]
so it exceeds $\vartheta C_*Y$ for large $T$. For $0<V|\delta|<1$ the
estimate concerns a difference quotient. At $\delta=0$ case B gives
$|\zeta'(\rho)|\ge V\exp((3/5)C_*\sqrt{V/\ell}-O_{M,D}(Y/L))$ under RH.

\Needspace{10\baselineskip}
Under GRH we can trade a lower prescribed level for more ordinates.
For $0<b\le C_*$ let $d(b)$ be the minimum of
$2\int_1^\infty g(t)^2\,\dd t/t$ over real measurable functions satisfying
\[
 \sqrt2\int_1^\infty g(t)\,\frac{\dd t}{t}\ge b,\qquad
 \int_1^\infty (2t-1)g(t)^2\,\frac{\dd t}{t}\le1.
\]
Cauchy--Schwarz gives $\int_1^\infty |g(t)|\,\dd t/t\le\sqrt{\log2}$.
The minimum describes the cost within this family of weights.
Section~\ref{sec:weights} evaluates it and gives $d(C_*)=d_*$.
We make no claim of optimality for the zero count.

\begin{theorem}\label{th:freq}
Assume GRH. Fix $M>0$ and $0<b\le C_*$. For all sufficiently large $T$
and each real $|\delta|\le MT$, there are at least
\begin{equation}\label{eq:freq}
 T\exp(-d(b)V/L)
\end{equation}
distinct ordinates $\gamma\in(T,2T)$ of zeros such that
\begin{equation}\label{eq:level}
 |\zeta^{(j)}(\rho+i\delta)|\ge \exp(bY)
 \begin{cases}
  \min\{1,V|\delta|\},&j=0,\\
  V^j,&1\le j\le Y/L
 \end{cases}
\end{equation}
simultaneously. The same assertion holds with the count and the
exponential factor replaced, respectively, by
\begin{equation}\label{eq:precise}
 T\exp\!\left(-d(b)V/\ell-O_{b,M}(V/L^2)\right)
 \quad\text{and}\quad
 \exp\!\left(b\sqrt{V/\ell}-O_{b,M}(Y/L)\right).
\end{equation}
The implied constants are uniform in $\delta$ and $j$.
In each version the set may depend on the shift, with one set of
simple zeros valid throughout $|\delta|\le V^{-3}$.
\end{theorem}

For $0<b<C_*$, Section~\ref{sec:weights} shows
$d(b)<d_*(b/C_*)^2$. A separate calculation in
Section~\ref{sec:exact} gives $d(1)<1/3$. Thus, under GRH, the level
$\exp(Y)$ is reached on at least $T\exp(-V/(3L))$ distinct ordinates
with the indicated normalizations. These counts are $T^{1-o(1)}$.

\begin{corollary}\label{th:long}
Under the hypotheses of Theorem~\ref{th:main}, one can choose the
same ordinates to satisfy, for $t=\gamma+\delta$,
\[
 |\zeta^{(j)}(\tfrac12+it)|\ge
 \left(\tfrac12\log\frac{|t|}{2\pi}\right)^j
 \exp\!\left(\vartheta C_*\sqrt{V/\ell}-O_{M,D}(Y/L)\right)
 \quad(1\le j\le c_M\sqrt T\,V)
\]
with $T/4\le |t|\le(M+2)T$ and some $c_M>0$.

Under GRH, fix $M>0$, $0<b<C_*$, $\Delta>d(b)$ and a nonnegative integer-valued
function $J(T)=o(Y)$. For all sufficiently large $T$ and each
$|\delta|\le MT$, at least $T\exp(-\Delta V/L)$ distinct zero ordinates
in $(T,2T)$ satisfy \eqref{eq:level} simultaneously with $Y/L$ replaced
by $J(T)$ in the order range, again omitting $j=0$ at $\delta=0$.
Each assertion admits one set of simple zeros throughout $|\delta|\le V^{-3}$.
\end{corollary}

\subsection{Comparison with previous work}
Soundararajan's resonance method \cite{sound} yields an exponential
constant $1$ on the scale $Y$ for the continuous maximum on $[T,2T]$.
On intervals such as $[\sqrt T,T]$, Bondarenko and Seip \cite{bs}
obtained the larger scale $\sqrt{\log T\,\log_3 T/\log_2 T}$, where
$\log_k$ denotes the $k$-fold iterated logarithm. De la Bret\`eche and
Tenenbaum \cite{bt} subsequently improved the constant.
Li \cite[Theorem~1.2]{li} considers values at zeros of a different
primitive Dirichlet $L$-function. For $\delta\ne0$, the pole of
$\zeta(s-i\delta)$ at $1+i\delta$ excludes it from the class in \cite[\S3]{li}.

\Needspace{5\baselineskip}
For $|\zeta'(\rho)|$, Ng \cite[Theorem~2]{ng} stated the constant
$1/\sqrt2-\eps$ on the scale $\sqrt{\log\gamma/\log_2\gamma}$ for
arbitrarily large ordinates under RH and a large zero-free region
for Dirichlet $L$-functions. At conductor $1$, Dell, Malik, Vatwani
and Wattanawanichkul \cite[Theorems~1.1 and~1.3]{dmvw} give lower
bounds for the maximum in every sufficiently large dyadic interval.
They obtain $\gg\exp(c_1 V^{1/4}/\sqrt L)$ under RH and $\gg\exp(c_2Y)$
assuming also a fixed zero-free half-plane $\Real s>1-\theta$
for all primitive Dirichlet $L$-functions, $0<\theta\le1/2$.
They discuss higher orders in the second remark on p.~4.
For $\zeta$, case B gives the constant $0.706446\ldots<1/\sqrt2$
under RH alone and counts ordinates common to a growing range of orders.

For bounded imaginary shifts, see Garunk\v{s}tis and Paliulionyt\.e
\cite[Theorem~1 and Corollary~3]{gp} on discrete second moments under RH.
Heap, Li and Zhao \cite[Theorem~2]{hlz} treat a twisted second moment
with two small shifts and polynomials of length $T^\theta$, $\theta<1/2$,
under coefficient restrictions. For fixed orders under RH, Kirila
\cite[Theorem~1.2 and Corollary~1.3]{kirila} gives upper bounds for
shifted and derivative moments, and Benli, Elma and Ng
\cite[Corollary~1.3]{ben} give lower bounds for derivative moments.
Bettin and Fazzari \cite[Theorem~1.3 and Corollary~1.4]{bf} count zeros
near values of logarithmic size, allowing the displacement to vary with
the zero. Their corollary for $k=1,2$ assumes RH.

\Needspace{8\baselineskip}
The immediate starting point for this paper is Hardy's
Theorem~1 \cite{hardy}. Under GRH, for sufficiently small fixed $\eps>0$, it gives
\[
 \max_{T\le\gamma\le2T}|\zeta(\rho+i\delta)|
 \gg_\eps |\delta|\exp\!\left((1/\sqrt5-\eps)Y\right)
\]
for $\exp(-(1/\sqrt5-\eps)Y)\le|\delta|\le 1/(VL)$.
Hardy suggests $1/\sqrt2$ as a possible constant. On this shift range
we obtain $(3/5)C_*$ under RH and $C_*=1.177410\ldots$ under GRH.
Both directions of the rational twist contribute. The extra factor
$V$ alone is within the exponential error, since $\log V=o(Y/L)$.

Benli, Elma and Ng \cite[Theorem~1.1]{ben} evaluated a discrete mean
of $\zeta(\rho+z)X(\rho)Y(1-\rho)$ for Dirichlet polynomials. The
arithmetic factors in our formula are consistent with their formulas
(9)--(11) after allowing for the choice of twist and of smoothing.
They assume submultiplicativity up to constants for both coefficient
sequences, $|z|\le 1/(15\log T)$ and length $O(T^{\theta_0})$ with
$\theta_0<1/2$, with additional divisor bounds in the unconditional case.
As explained after their Theorem~1.1, the asymptotic range depends
on the coefficients and the error term. They discuss corrections
to the mean-value calculation of \cite{ngmean}.
We prove our estimates independently. Xu \cite[Theorem~5.1]{xu}
allows a long polynomial on products of a fixed number of primes
in a mollified derivative moment under RH, with mollifier length below
$T^{1/2}$. Our GRH estimate allows matrix weights, imaginary shifts
of order $T$ and both indices up to $T^{1-\beta}$ for fixed
$0<\beta<1$. Its error depends on the coefficients, so sparsity
matters for long polynomials. Our RH estimate uses shorter polynomials
with specific coefficients.
\subsection{The argument}
For a finite set $\ssset\subset[1,K]$ of positive integers we use
\[
 R(t)=\sum_{\substack{a,b\in\ssset\\(a,b)=1}}r(a)r(b)(a/b)^{-it}.
\]
Related rational sets occur, up to dilation, in the G\'al sums
of de la Bret\`eche and Tenenbaum \cite[\S2.2]{bt} and Dong and Wei
\cite[\S4.2]{dw}. Dong, Wang, Zhang and Zhao \cite[\S\S2, 4]{dwwz}
use signed rational weights and block restrictions for small central
values. For integer resonators Dong and Zhao \cite[\S5.1]{dz} control
length times support size with prime cost $2\log p-\log\log q$ for
modulus $q$. We allow both signs of the prime exponents and bound $K$
and $|\ssset|$ separately. The ratio of two frequencies is $m/k$ with
$m,k\le K^2$. Under GRH, Sections~\ref{sec:smoothed} and
\ref{sec:average} average the numerator of the reduced ratio inside a
Dirichlet character mean square, as in \eqref{eq:char}. This gives
an error $\sqrt T K|\ssset|\exp(O(V/L))$ for both matrices used below.

Section~\ref{sec:sparse} charges a prime $\log p$ for height and
approximately $\log p-\ell$ for support size. Each interval of unit
length in $\log p$ has its own cap on the number of prime factors.
The Euler products in Section~\ref{sec:products} retain the exact
coprimality conditions. Under RH, the logarithmic derivatives of
nonprincipal $L$-functions may contribute additional poles when we
move the contour. Section~\ref{sec:rh} groups their residues by primitive
character before taking absolute values. On the right edge the leading
oscillatory terms at each prime outside the conductor have purely
imaginary sum. Section~\ref{sec:regroup} bounds the remaining terms.
We combine the conductor weight with a zero count on unit intervals.
In case B we select a divisor of each conductor according to the prime
weights. The common divisor improves the spacing in the large sieve.
H\"older's inequality combines this estimate with an unweighted count.

In Section~\ref{sec:second} the first moment with the resonator fixed
has limit profile $\Phi(w)=1-\int_0^1\e^{-vw}\dd v$, where $w=z\log T$.
Its simple zero at the origin gives a relative estimate for arbitrarily small shifts.
For larger shifts we move the resonator with the evaluation point.

The same section transfers a continuous mixed second moment
to samples at the zeros. Section~\ref{sec:good} controls the mass of
the samples where the resonator is too large. Section~\ref{sec:count}
combines these estimates with a pointwise derivative comparison.
Theorem~\ref{pr:optimal} gives the two leading terms for a finite
integer-ratio quadratic form under the stated support constraints.
It places no upper bound on the maximum of $|\zeta|$.

\subsection{Methodology}\label{sec:method}
We use resonance, a constrained quadratic minimization to choose the
weights, and conditional entropy to bound the finite form.
The authors used ChatGPT 6.1 Terra for language editing and numerical
checks of constants in the original manuscript. OpenAI Codex assisted
with mathematical review, development of the RH estimates and
the level-dependent and second-order bounds, the mixed moment and
derivative arguments, numerical checks, and preparation of the revised text.

\section{A smoothed first moment for a rational twist}\label{sec:smoothed}
\subsection{Shifts and notation}
For this section and the next let $0<\beta<1$ be fixed and
$1\le N\le T^{1-\beta}$. No assumption on the factorization of the
integers in $[1,N]$ is imposed.
Fix $M,M_0>0$ and a nonnegative $W\in C_c^\infty((1,2))$ with integral $1$. Use $X=T/(2\pi)$, $e(x)=\exp(2\pi i x)$,
$\mathcal L=\int W(v)\log(Xv)\dd v=V+O(1)$ and
\begin{equation}\label{eq:range}
 z=i\delta,\quad |\delta|\le MT,\qquad\text{or}\qquad
 |z|\le M_0/V,\qquad \lambda=\Imag z/T.
\end{equation}
We require a sign $\sg\in\{-1,1\}$ such that
$\sg(v+\lambda)\ge1/4$ on $\operatorname{supp} W$.
For $|\delta|\le T/2$ or on the small disk any such $W$ works with
$\sg=1$. For the full real shift range we use two fixed weights,
both of integral one. If $\delta\ge-3T/2$, take $W$ supported in
$(7/4,15/8)$ and $\sg=1$. Otherwise take $W$ supported in
$(9/8,5/4)$ and $\sg=-1$. Thus
\begin{equation}\label{eq:support}
 T/4\le \sg(\gamma+\Imag z)\le (M+2)T
 \qquad\text{on the support of } W(\gamma/T)
\end{equation}
for large $T$. Define on $u>0$
\[
 W_\lambda(u)=W(\sg u-\lambda),\qquad
 \widehat W_\lambda(s)=\int_0^\infty W_\lambda(u)u^{s-1}\dd u.
\]
The translated weights have mass one and uniformly bounded smooth
norms, with support in $[1/4,M+2]$. Implied constants may depend on
$\beta,M,M_0$ and the fixed weights.
Use the convention $D_z(j)=\sum_{d\mid j}\Lambda(d)d^{-z}$.
For $x=m/k=h/q$ with $m,k\le N$ and $(h,q)=1$, put
\[
 S_x(z)=\sum_\rho W(\gamma/T)\zeta(\rho+z)x^{\rho+z-1/2}.
\]
Thus at $z=i\delta$ the twist is evaluated
at the shifted ordinate.

\begin{lemma}\label{le:contour}
Under RH, uniformly in \eqref{eq:range} subject to the support condition,
\begin{align}
 S_x(z)={}& X\frac{\one_{q=1}}{\sqrt h}\big(\mathcal L-D_{-z}(h)\big)
   -\sqrt x\sum_{j\ge1} D_z(j)e(\sg xj) W_\lambda(xj/X) \notag\\
 &\quad+O\big(\sqrt T\,V^3(\sqrt x+1/\sqrt x)\big).
 \label{eq:basic}
\end{align}
\end{lemma}

\subsection{Moving the logarithmic derivative}
\begin{proof}[Proof of Lemma~\ref{le:contour}]
Write $\zeta(w)=\chi_0(w)\zeta(1-w)$, with
$\chi_0(w)=\pi^{w-1/2}\Gamma((1-w)/2)/\Gamma(w/2)$.
Take $\kappa=1+(M_0+3)/V$. For $w=\sigma+it$ write
\[
 G(w)=\zeta(w)x^{w-1/2}\frac{\zeta'}{\zeta}(w-z),\qquad
 \mathcal I_\sigma(G)=\frac1{2\pi}\int_{\mathbb R}G(\sigma+it)W(t/T-\lambda)\dd t .
\]
Apply Cauchy--Green in $1-\kappa<\sigma<\kappa$. Since the weight
depends only on $t$, its $\bar w$ derivative is $iW'(t/T-\lambda)/(2T)$.
Thus
\[
 S_x(z)=\mathcal I_\kappa(G)-\mathcal I_{1-\kappa}(G)
 -\frac{i}{2\pi T}\int_{1-\kappa}^{\kappa}
   \int_{\mathbb R}G(w) W'(t/T-\lambda)\dd t\dd\sigma .
\]
Truncate beyond the support and excise small disks about the poles.
The right edge is traversed upwards. On the support, $|t|$ and
$t-\Imag z$ are both comparable to $T$, excluding $w=1$, $w-z=1$
and the trivial zeros of $\zeta(w-z)$. By RH,
$1-\kappa<1/2+\Real z<\kappa$. At $w=\rho+z$ the weight is $W(\gamma/T)$
and the residue of $G$ is $\zeta(\rho+z)x^{\rho+z-1/2}$ times the
multiplicity of $\rho$. This also covers removable singularities.
For $|t|\asymp T$ the strip convexity bound is
\begin{equation}\label{eq:convex}
 |\zeta(\sigma+it)|\ll V T^{(1-\sigma)/2}
 \qquad(1-\kappa\le\sigma\le\kappa).
\end{equation}
Indeed, fix $t$ and apply the three-lines theorem in the free complex
variable $w$ to $\zeta(w)(w-1)(w+1)^{-1}\exp((w-it)^2)$.
Evaluate at $w=\sigma+it$.
On the right absolute convergence gives $O(V)$, and on the left
the functional equation and Stirling's formula give
$O(VT^{\kappa-1/2})$. The Gaussian controls the tails, and the ratio
removing the pole is bounded below at the point of evaluation.
Interpolation gives exponent $(\kappa-\sigma)/2$, which differs
from $(1-\sigma)/2$ by $O(1/V)$.
Since $|\log x|\le V$, we have $|x^{w-1/2}|\ll\sqrt{x}+1/\sqrt{x}$
in the strip. The area term is therefore bounded in modulus by a constant times
\[
 \frac{V}{\sqrt T}(\sqrt x+1/\sqrt x)
 \int_{1-\kappa}^{\kappa}\int_{t/T-\lambda\,\in\,\operatorname{supp} W}
 \left(1+\left|\Z(w-z)\right|\right)\dd t\dd\sigma .
\]
The double integral is $O(TV)$ by the local partial fraction
expansion of $\zeta'/\zeta$ and the bound $O(V)$ for the number of zeros
in a unit interval \cite[Chs.~9, 14]{titch}. More precisely, off the poles
\[
 \frac{\zeta'}{\zeta}(w-z)=
 \sum_{|\gamma+\Imag z-t|\le1}\frac1{w-z-\rho}+O(V)
\]
uniformly on this region. The absolute value of each summand integrates
to $O(1)$ over its unit neighbourhood in height, by local integrability of $1/|w|$ in
two dimensions. There are $O(TV)$ summands over the whole strip.
This also justifies shrinking the excised disks to points.

On the left use
\[
 \Z(w-z)=\frac{\chi_0'}{\chi_0}(w-z)-\Z(1-w+z).
\]
The term with $\chi_0'/\chi_0$ can be moved back to the right by the
same argument, with no poles and an admissible area term. Thus the
two right-line contributions use the multiplier
$(\zeta'/\zeta)(w-z)-(\chi_0'/\chi_0)(w-z)$. The latter logarithmic
derivative with its minus sign is $\log((t-\Imag z)/(2\pi))+O(1/T)$.
The product $\zeta(w)(\zeta'/\zeta)(w-z)$ has Dirichlet coefficients
$-D_{-z}(j)$. Integration by parts isolates the diagonal $j=x$.
For $j\ne x$ one has $|\log(x/j)|\gg N^{-1}$, and $T/N\ge T^\beta$. Indeed if $j\asymp x$ the nonzero integer
$|m-kj|$ is at least one. The diagonal requires $q=1$ and $j=h$.
Here $x^{\kappa-1/2}j^{-\kappa}=1/\sqrt h$ and the change
$v=t/T-\lambda$ gives $\int W(v)\log(Xv)\dd v=\mathcal L$.
This yields the first term of \eqref{eq:basic}. The sums of the absolute
coefficients on the right line are bounded using
\[
 \sum_{j\ge1}|D_{-z}(j)|j^{-\kappa}
 \le \zeta(\kappa)\left(-\Z(\kappa-\Real z)\right)\ll_{M_0} V^2.
\]
The logarithmic main term after $t=Tv$ is
$\log(X(v-\lambda))$, with derivatives of positive order uniformly
bounded on the support. For any fixed integer $J\ge1$ the total
off-diagonal from the smooth parts is
$O_{J,M_0,W}(T\sqrt{x}\,V^2(N/T)^J)$. The $O(1/T)$ remainder contributes
$O(\sqrt{x}\,V)$. Take $J>2/\beta$.

\medskip\noindent\textit{The left integral.}
The remaining integral is
$-\mathcal I_{1-\kappa}(\chi_0(w)x^{w-1/2}\sum_{j\ge1}D_z(j)j^{w-1})$.
Put $t=\sg Tv$ on the support, so $v>0$. For $\sg=-1$ the reversed limits cancel the sign in $\dd t$. Stirling's formula gives
\[
 \chi_0(1-\kappa+it)=\e^{i\sg\pi/4}(|t|/2\pi)^{\kappa-1/2-it}\e^{it}
  \big(1+O(T^{-1})\big).
\]
The integrated error is $O(\sqrt{T/x}\,V^2)$ since
$\sum |D_z(j)|j^{-\kappa}\ll V^2$. Put $y=xj/X$. Apart from the
coefficient and the outer minus sign, the leading integral equals
\[
 \e^{i\sg\pi/4}\sqrt{xX}\,y^{-\kappa}
 \int_0^\infty W_\lambda(v)v^{\kappa-1/2}
       \exp\!\big(i\sg T v(1+\log(y/v))\big)\dd v.
\]
More generally take a smooth amplitude weight supported in
$[a,b]\subset(0,\infty)$, with bounded derivatives. Here one can take
$a=1/4$, $b=M+2$. For $a/2\le y\le2b$ the phase
$f_y(v)=v(1+\log(y/v))$ is stationary at $v=y$ with $f_y''(y)=-1/y$.
Uniform one-dimensional stationary phase gives
$\sqrt{x}\,e(\sg xj)W_\lambda(y)+O(\sqrt x/T)$. Indeed $f_y(y)=y$
and the Gaussian factor is $\e^{-i\sg\pi/4}\sqrt{2\pi y/T}$.
Its phase cancels the prefactor phase, and
$y^{-\kappa}y^{\kappa-1/2}\sqrt y=1$. The remaining oscillation is
$\e^{i\sg Ty}=e(\sg xj)$. The error is
uniform even if $y$ approaches the boundary of the support. To see
this, isolate a fixed small neighbourhood of $y$ and change variables
there to $\operatorname{sgn}(v-y)\sqrt{2(y-f_y(v))}$. The change and
its inverse have uniformly bounded derivatives of every fixed order
on that neighbourhood. The smooth zero extension of $W_\lambda$ gives
a bounded family of amplitudes. The first stationary phase remainder is
$O(T^{-3/2})$ before multiplication by $\sqrt{xX}\,y^{-\kappa}$, by the
one-dimensional stationary phase theorem \cite[Theorem~7.7.5]{hormander}.
Away from that neighbourhood integration by parts applies uniformly. The summed central error
is $O(V/\sqrt x)$ since $j\asymp T/x$, $x\le N$ and $|D_z(j)|\ll_{M_0} V$ there. Outside this interval $|f_y'(v)|\ge\log 2$ on the support, so two integrations by parts
give $O(\sqrt x\,T^{-3/2} y^{-\kappa})$ for each integral. Since
\[
 \sum_{j\ge1}|D_z(j)|y^{-\kappa}
 \ll (X/x)^{\kappa}V^2\ll (T/x)V^2,
\]
the total is $O(V^2/\sqrt{Tx})$. This proves the lemma.
\end{proof}

\section{Two mean values for matrices of twists}\label{sec:average}
\subsection{Statement and reduction}
For $1\le m,k\le N$ let $b_{km}$ be complex coefficients and assume
that, for some nonnegative sequence $f$ supported in $[1,N]$,
\begin{equation}\label{eq:major}
 |b_{km}|\le f(k)f(m).
\end{equation}
Write $\|f\|_p=(\sum_{n\le N}f(n)^p)^{1/p}$.
The coefficients may depend on $T$ and $z$.
In all double sums below $m/k=h/q$ is in lowest terms. Define
\[
 P_z(q)=\prod_{p\mid q}\frac{p(1-p^{-z})}{p-1},\qquad
 J_z(q)=\frac{\Lambda(q)q^{-z}}{\prod_{p\mid q}(1-p^{-1-z})}.
\]
Empty products equal one and $\Lambda(1)=0$.
Implied constants may depend on the fixed parameters and test functions,
uniformly in $N$, the matrix and the shift. We use the elementary bound
\begin{equation}\label{eq:div}
 d_2(n)=\sum_{d\mid n}1\le\e^{O(V/L)}\qquad(n\le T^2).
\end{equation}
Indeed primes at most $\sqrt V$ contribute $O(\sqrt V L)$ to the
logarithm, while larger primes have total multiplicity $O(V/L)$.

\begin{proposition}\label{pr:mean}
Assume GRH. For $z\ne0$ as in Section~\ref{sec:smoothed},
\begin{align}
 \sum_{k,m} b_{km}S_{m/k}(z)
   &= X\sum_{k,m}\frac{b_{km}}{\sqrt{hq}}\,\mathcal M_z(h,q)
       +O\big(\sqrt{TN}\,\e^{O(V/L)}\|f\|_1\|f\|_2\big), \label{eq:moment}\\
 \mathcal M_z(h,q)
   &=\one_{q=1}\left(\mathcal L-D_{-z}(h)+\Z(1+z)\right)
          - J_z(q)\notag\\
   &\qquad-\zeta(1-z)X^{-z}\widehat W_\lambda(1-z)\,h^zP_z(q).
 \notag
\end{align}
The estimate is uniform over matrices satisfying \eqref{eq:major}.
\end{proposition}
\begin{proof}
The errors of Lemma~\ref{le:contour} can be summed, since
\[
 \sum_{m,k}f(m)f(k)\sqrt{m/k}
 \le \sqrt N\|f\|_1\,\|f\|_2\Big(\sum_{k\le N}1/k\Big)^{1/2}
 \ll \sqrt{NV}\|f\|_1\|f\|_2 .
\]
The reciprocal factor gives the same bound on interchanging $m$ and $k$.
It remains to analyze the additive sum in the lemma.

\medskip\noindent\textit{Character expansion and the error integral.}
Write $l=(j,q)$, $j=lv$, $Q=q/l$. For fixed $l\mid q$ the condition on $v$ is precisely $(v,Q)=1$, even when $(l,Q)>1$. For $(hv,Q)=1$,
\[
 \begin{aligned}
 e(\sg hv/Q)&=\sum_{\psi\bmod Q}a_Q(\psi)\psi(h)\psi(v),\\
 a_Q(\psi)&=\frac{1}{\varphi(Q)}
 \sum_{u\bmod Q}^{*}e(\sg u/Q)\overline{\psi(u)},\qquad
 \sum_{\psi\bmod Q}|a_Q(\psi)|^2=1.
 \end{aligned}
\]
These identities follow from Fourier inversion and Parseval on the
group of units. The star denotes summation over this group. For $Q=1$
there is one character, identically equal to one.

For $\Real s>1+|\Real z|$ the inner Dirichlet series is
\begin{align}
 F_{l,\psi}(s,z)
 &=\sum_{v\ge1}\frac{\psi(v)D_z(lv)}{v^s}\notag\\
 &=L(s,\psi)\left(
 D_z(l)-\frac{L'}{L}(s+z,\psi)
 +\sum_{p^\nu\parallel l}(p^{-\nu z}-1)
   \frac{\psi(p)\log p}{p^{s+z}-\psi(p)}
 \right). \label{eq:F}
\end{align}
Indeed, after extracting $D_z(l)$ the additional powers of a prime $p$
in $v$ carry the factor $p^{-v_p(l)z}$. Identity \eqref{eq:F} holds also when
$p\mid Q$ and $\psi(p)=0$.

Mellin inversion of the additive sum, including $\sqrt x$, gives for
each $l,\psi$ the integral on $\Real s=2$ of
\begin{equation}\label{eq:mellin}
 X^s\widehat W_\lambda(s)\,(q/h)^{s-1/2}l^{-s}
 a_Q(\psi)\psi(h) F_{l,\psi}(s,z)\,\frac{\dd s}{2\pi i}.
\end{equation}

\head{Bounds on the displaced line}
Take $\sigma_0=1/2+1/L$. Shift the Mellin line to $\Real s=\sigma_0$.
Since $|\Real z|\le M_0/V$, under GRH only the principal character
can contribute poles, at $1$ and $1-z$. We need a quantitative bound as $\sigma_0$
approaches $1/2$. Uniformly for $Q\le N$, $|t|\le T^2$, $s=\sigma_0+it$,
\begin{equation}\label{eq:dir}
 |L(s,\psi)|\le\e^{O(V/L)},\qquad
 \left|\frac{L'}L(s+z,\psi)\right|\ll L^2 V .
\end{equation}
For primitive nonprincipal characters use Chirre \cite[Theorem~1(i)]{Chirre}.
The analytic conductor $\mathfrak c$ is $\ll Q(3+|t|)\ll T^4$.
For large $\mathfrak c$ the required lower bound on
$(1-\sigma_0)^2\log\log\mathfrak c$ holds since $\sigma_0\to1/2$.
The upper coefficient stays bounded since
$H_1(-x)=\log(1+x)/x\le1$ for $0<x<1$ in that theorem.
Hence $\log|L(s,\psi)|\ll\log\mathfrak c/\log\log\mathfrak c\ll V/L$.
For $\zeta$ use Carneiro and Chandee \cite[Theorem~1]{CC}, in the
range $(\sigma_0-1/2)\log\log |t|=O(1)$ at large heights.
Compactness covers bounded primitive conductor and height. The omitted
Euler factors cost at most $d_2(Q)$ in modulus.

For the logarithmic derivative put $u=t+\Imag z$. Use the disks
centered at $2+iu$ of radii $3/2-1/(8L)$ and $3/2-1/(4L)$.
For nonprincipal characters $L(w,\psi)$ has no zeros there. For
principal characters use $(w-1)L(w,\psi)/(w+1)$ with the pole removed.
Choose the branch of the logarithm bounded at the center by the
Euler series and the bounded logarithm of the pole-removing factor.
On the larger disk its real part is bounded \emph{above} by
$C\log(3Q(2+|u|))$. Indeed for nonprincipal $\psi$, partial summation
using $|\sum_{n\le y}\psi(n)|\le Q$ gives
$|L(w,\psi)|\ll Q(1+|w|)$. In the principal case use polynomial
growth of the pole-removed zeta function and bound the finite Euler
product by $d_2(Q)$.
Borel--Carath\'eodory bounds its modulus on the smaller disk by
$O(L\log(3Q(2+|u|)))$. Since $s+z$ lies a distance $\gg1/L$ inside
this disk, Cauchy's estimate proves the second part of \eqref{eq:dir}.
The removed factor costs $O(1)$ there, since $s+z$ stays away from $1$.

In \eqref{eq:F}, $|D_z(l)|\ll_{M_0}\log l$,
$|p^{-\nu z}|\ll_{M_0}1$ for $p^\nu\parallel l$, and
$|p^{s+z}-\psi(p)|\gg p^{1/2}$. The finite correction is $O_{M_0}(V)$.
For $|t|>T^2$ the disk argument bounds the logarithmic derivative by
$O(L^2\log(3Q(2+|t|)))$. Polynomial growth of $L$ then suffices by
rapid decay of $\widehat W_\lambda$. On horizontal segments with
$|t|>T^2$ and $\sigma_0\le\Real s\le2$ the same disks give polynomial
bounds, justifying the shift. In particular, for each $l,Q$,
\[
 \int_{\mathbb R}|\widehat W_\lambda(\sigma_0+it)|
 \max_{\psi\bmod Q}|F_{l,\psi}(\sigma_0+it,z)|\dd t\ll\e^{O(V/L)}.
\]
Indeed the bounds up to $T^2$ are uniform in $\psi$, and beyond $T^2$
a fixed polynomial in $|t|$ suffices. The support bounds of
Section~\ref{sec:smoothed} give uniform Mellin decay of every fixed order.

\head{Averaging before taking absolute values}
The important point is to sum over $h$ \emph{before} estimating the
character expansion. Fix $k$ and $g=(m,k)\mid k$, so $q=k/g$ and $m=gh$.
In \eqref{eq:mellin} the character polynomial is
\[
 B_\psi(s)=\sum_{\substack{h\le N/g\\(h,q)=1}}
 b_{k,gh}\,h^{1/2-s}\psi(h).
\]
For $\Real s=\sigma_0$, orthogonality gives exactly
\[
 \sum_{\psi\bmod Q}|B_\psi(s)|^2
 =\varphi(Q)\sum_{a\bmod Q}^{*}
 \left|\sum_{\substack{h\le N/g,\ (h,q)=1\\ h\equiv a\bmod Q}}
 b_{k,gh}\, h^{1/2-s}\right|^2 .
\]
Using $|h^{1/2-s}|\le1$, Cauchy--Schwarz and Parseval give
\begin{align}
 \sum_\psi |a_Q(\psi) B_\psi(s)|
 &\le \Big(\sum_\psi |B_\psi(s)|^2\Big)^{1/2}\notag\\
 &\le \big(\varphi(Q)(1+N/(gQ))\big)^{1/2}
    \Big(\sum_h|b_{k,gh}|^2\Big)^{1/2}
 \le \sqrt{2N/g}\, f(k)\|f\|_2 .\label{eq:char}
\end{align}
In the last sum the same range of $h$ is understood. Each residue
class contains at most $1+N/(gQ)$ indices. Also $\varphi(Q)(1+N/(gQ))\le Q+N/g\le2N/g$.
Equation \eqref{eq:F} is independent of $h$. This permits the
mean square even when the original matrix does not factor.
Since $X^{\sigma_0}q^{1/L}\ll \sqrt T\,\e^{2V/L}$, the total new-line
contribution after integration is
\[
 \ll \sqrt{TN}\,\e^{O(V/L)}\|f\|_2
 \sum_{k\le N}f(k)\sum_{g\mid k}g^{-1/2}
              \sum_{l\mid k/g}l^{-\sigma_0}
 \ll \sqrt{TN}\,\e^{O(V/L)}\|f\|_1\|f\|_2 .
\]
Here the two divisor sums together are bounded by $d_2(k)^2$.

\medskip\noindent\textit{The two residues, including nonsquarefree moduli.}
For fixed $h,q$ the principal character for the integer $j$ has
modulus $q/(q,j)$. Its Fourier coefficient is
$\mu(q/(q,j))/\varphi(q/(q,j))=c_q(j)/\varphi(q)$, independent of $\sg$.
Here $c_q$ is the Ramanujan sum. The identity
$c_{p^a}(j)=p^a\one_{p^a\mid j}-p^{a-1}\one_{p^{a-1}\mid j}$
and multiplicativity give, for $\Real s>1$,
\[
 \sum_{j\ge1}\frac{c_q(j)}{\varphi(q)j^s}=\frac{\zeta(s)}{q^s}P_{1-s}(q).
\]
For each prime power $p^v$ put $Q_v=q/(q,p^v)$. Since
$q/(q,p^v n)=Q_v/(Q_v,n)$, we have
$c_q(p^v n)/\varphi(q)=c_{Q_v}(n)/\varphi(Q_v)$.
Expanding $D_z$ for $\Real s>1+|\Real z|$ now gives
\[
 \sum_{j\ge1}\frac{D_z(j)c_q(j)}{\varphi(q)j^s}
 =\zeta(s)\sum_p\log p\sum_{v\ge1}p^{-v(s+z)}
 \frac{P_{1-s}(Q_v)}{Q_v^s}.
\]
Replacing $Q_v$ by $q$ gives $-\zeta(s)q^{-s}P_{1-s}(q)\Z(s+z)$.
The difference inside the prime sum involves only $p\mid q$ and
converges normally near $1$ and $1-z$ since $\Real(s+z)>0$ there.

At $s=1$ we have $P_0(Q_v)=\one_{Q_v=1}$. If $q$ has two distinct
prime factors, every $Q_v>1$, so the correction contributes zero to
the residue. For $q=p^a$ the terms with $v\ge a$ contribute
$\log p\cdot p^{-a(1+z)}/(1-p^{-1-z})=J_z(q)/q$.
Including $q=1$, the residue at $1$ is therefore
$-\one_{q=1}(\zeta'/\zeta)(1+z)+J_z(q)/q$.
The residue at $1-z$ is $\zeta(1-z)q^{z-1}P_z(q)$.
Multiplication by $\sqrt{x}(X/x)^s\widehat W_\lambda(s)$ and the
minus sign in \eqref{eq:basic} give \eqref{eq:moment}.
\end{proof}
\subsection{Normalization and cancellation at zero shift}
For comparison with the unshifted twist $x^{\rho-1/2}$, multiply
the kernel in \eqref{eq:moment} by $(h/q)^{-z}$. The two denominator
factors become
\[
 (h/q)^{-z}J_z(q)=\frac{\Lambda(q)}{h^z\prod_{p\mid q}(1-p^{-1-z})},
 \qquad
 (h/q)^{-z}h^zP_z(q)=q^z\frac q{\varphi(q)}\prod_{p\mid q}(1-p^{-z}).
\]
These are the local factors in \cite[eq.~(10)]{ben}.
We check the cancellation separately for each reduced ratio.
With $T,h,W$ fixed and $z\to0$,
\[
 X^{-z}\widehat W_\lambda(1-z)h^z
 =1+z(\log h-\mathcal L)+O_T(|z|^2).
\]
In fact the dependence of $W_\lambda$ adds $O(|z||\lambda|)$ after
translating the Mellin integral. For $q=1$ the constants from the
Laurent expansions of $\zeta'/\zeta$ and $\zeta$ cancel, as do
$\mathcal L-\log h$ and $\log h-\mathcal L$, since $D_0(h)=\log h$.
For $q=p^a$ one has $P'_0(q)=p\log p/(p-1)=J_0(q)$, where the
prime denotes differentiation in $z$. For $q$ divisible by two
distinct primes, $P_z(q)=O_q(|z|^2)$ and $J_z(q)=0$. Thus
$\mathcal M_z(h,q)\to0$ in every case, as required by
$S_x(0)=0$. Uniformity for tiny shifts will be obtained from an
analytic function in Section~\ref{sec:second}, without differentiating
the translated weight.

\subsection{A continuous second moment with the same error}
For smooth $U$ supported on $[a,b]\subset(0,\infty)$ let
$\widehat U(s)=\int_0^\infty U(v)v^{s-1}\dd v$ and put
\[
 I_x(U)=\frac1{2\pi}\int_{\mathbb R}U(t/T)
 |\zeta(\tfrac12+it)|^2x^{it}\dd t .
\]

\begin{proposition}\label{pr:second}
Under GRH, for every matrix satisfying \eqref{eq:major},
\begin{align}
 \sum_{k,m} b_{km} I_{m/k}(U)
 &=X\sum_{k,m}\frac{b_{km}}{\sqrt{hq}}
 \int U(v)(\log(Xv)+2\gamma_{\rm E}-\log(hq))\dd v\notag\\
 &\quad+O\big(\sqrt{TN}\,\e^{O(V/L)}\|f\|_1\|f\|_2\big),
 \label{eq:continuous}
\end{align}
where $\gamma_{\rm E}$ is Euler's constant. The constants may depend
on $U$ and $\beta$.
\end{proposition}
\begin{proof}
For a fixed $x$ move the line in $I_x(U)$ from $\Real w=1/2$ to
$\Real w=-3/V$ using Cauchy--Green with integrand
$\zeta(w)\zeta(1-w)x^{w-1/2}$ and weight $U(t/T)$.
There are no poles on the support. The product of the two convexity
bounds in \eqref{eq:convex} is $\ll V^2\sqrt T$ throughout this strip.
The area term is thus $\ll V^2\sqrt T(\sqrt x+1/\sqrt x)$.
The integral on the left enters with positive sign. There
$\zeta(w)\zeta(1-w)=\chi_0(w)\sum_{n\ge1}d_2(n)n^{w-1}$.
Applying the left-line calculation of Lemma~\ref{le:contour} with
positive height gives
\[
 I_x(U)=\sqrt{x}\sum_{n\ge1} d_2(n)e(xn)U(xn/X)
   +O\big(\sqrt T\,\e^{O(V/L)}(\sqrt x+1/\sqrt x)\big).
\]
In detail, the Stirling error uses $\sum d_2(n)n^{-1-3/V}\ll V^2$.
For $a/2\le xn/X\le 2b$ one has $n\asymp T/x\ll T^{2-\beta}$.
The individual stationary phase error $O(\sqrt x/T)$ thus sums to
$O(\e^{O(V/L)}/\sqrt x)$ by \eqref{eq:div}. Outside this enlarged
interval the same two integrations by parts give $O(V^2/\sqrt{Tx})$.

Apply \eqref{eq:mellin} with $U$ in place of $W_\lambda$, sign $+1$,
$l=(n,q)$ and $Q=q/l$. The series replacing \eqref{eq:F} is
\[
 \sum_{v\ge1}\frac{\psi(v)d_2(lv)}{v^s}
 =L(s,\psi)^2\prod_{p^r\parallel l}(r+1-r\psi(p)p^{-s}).
\]
This follows by summing $\sum_{j\ge0}(r+1+j)y^j$ at
$y=\psi(p)p^{-s}$, including $y=0$. The product is bounded by
$d_2(l)^2$ for $\Real s\ge\sigma_0$. Neither it nor the $L$-functions
depend on $h$. Consequently \eqref{eq:dir} and \eqref{eq:char} give
the same matrix error after shifting to $\sigma_0$.

In the series for $d_2$, dividing the local sum restricted to $p^r\mid n$
by the full local sum gives $p^{-rs}(r+1-rp^{-s})$ for $r\ge0$.
For each $p^r\parallel q$ take $p$ times this ratio minus the ratio
for $r-1$, then divide by $p-1$, as prescribed by $c_{p^r}/\varphi(p^r)$. Thus
\[
 \sum_{n\ge1}\frac{d_2(n)c_q(n)}{\varphi(q)n^s}
 =\frac{\zeta(s)^2}{q^s}\prod_{p^r\parallel q}
 \left(1+r\frac{p+1-p^s-p^{1-s}}{p-1}\right).
\]
At $s=1$ each parenthesis equals one and has derivative $-r\log p$,
so the product has derivative $-\log q$. The product multiplied by
$X^s x^{1/2-s}q^{-s}$ has value $X/\sqrt{hq}$ and logarithmic derivative
$\log(X/x)-2\log q=\log(X/(hq))$ there.
The first two Laurent coefficients of $\zeta(s)^2$ are $1$ and
$2\gamma_{\rm E}$, so the Mellin residue is
\[
 \frac{X}{\sqrt{hq}}\left\{\widehat U'(1)
 +\left(\log\frac X{hq}+2\gamma_{\rm E}\right)\widehat U(1)\right\}.
\]
If $\widehat U(1)=0$, only the derivative term remains, and if also
$\widehat U'(1)=0$ the singularity is removable. Substituting
$\widehat U'(1)=\int U(v)\log v\dd v$ proves \eqref{eq:continuous}.
\end{proof}

\section{A sparse rational resonator}\label{sec:sparse}
\subsection{Weights and the two size restrictions}\label{sec:weights}
To evaluate the minimum defining $d(b)$ in Theorem~\ref{th:freq},
take $\alpha\ge0$ and put
\[
 g_\alpha(t)=\frac{1}{2t-1+\alpha},\qquad
 I_j=I_j(\alpha)=\int_1^\infty g_\alpha(t)^j\,\frac{\dd t}{t}
 \quad(j=1,2,3).
\]
The cost of this weight is
\[
 E_\alpha=\int_1^\infty(2t-1)g_\alpha(t)^2\,\frac{\dd t}{t}
 =I_1-\alpha I_2>0,\qquad
 E_\alpha+I_2=2\int_1^\infty g_\alpha(t)^2\dd t=\frac1{1+\alpha}.
\]
The normalized function $g_\alpha/\sqrt{E_\alpha}$ saturates the second constraint.
Write
\[
 C_\alpha=\frac{\sqrt2\,I_1}{\sqrt{E_\alpha}},\qquad
 \kappa_\alpha=\frac{I_2}{2E_\alpha}.
\]
Direct integration gives
\[
 I_1(\alpha)=
 \begin{cases}
   \log((1+\alpha)/2)/(\alpha-1),&\alpha\ne1,\\
   1/2,&\alpha=1.
 \end{cases}
\]
In particular $I_1(0)=\log 2$, $I_2(0)=1-\log 2$,
$C_0=C_*$ and $4\kappa_0=d_*$. The bound $g_\alpha(t)\le 1/t$ for
$t\ge1$, $\alpha\ge0$ justifies differentiation under the integral,
giving $I_1'=-I_2$ and $I_2'=-2I_3$. Hence
\[
 \kappa'_\alpha=-\frac{I_1I_3-I_2^2}{E_\alpha^2}<0,\qquad
 \frac{C'_\alpha}{C_\alpha}=\frac{\alpha E_\alpha}{I_1}\kappa'_\alpha,
 \qquad \left(\frac{I_2}{I_1^2}\right)'=
 \frac{2E_\alpha^2}{I_1^3}\kappa'_\alpha .
\]
The strict inequality follows from Cauchy--Schwarz since $g_\alpha$
is nonconstant. Thus $C_\alpha$ is strictly decreasing on $[0,\infty)$.
As $\alpha\to\infty$, the formula for $I_1$ and its derivative give
$I_1\sim(\log\alpha)/\alpha$ and $I_2\sim(\log\alpha)/\alpha^2$.
Using $E_\alpha=1/(1+\alpha)-I_2$ gives $E_\alpha\sim1/\alpha$
and hence $C_\alpha\to0$. For each $0<b\le C_*$ there is therefore
a unique $\alpha_b\ge0$ such that $C_{\alpha_b}=b$.

For any admissible $g$, Cauchy--Schwarz with weight $2t-1+\alpha_b$ gives
\[
 \frac{b^2}{2}\le\left(\int_1^\infty g(t)\,\frac{\dd t}{t}\right)^2
 \le I_1(\alpha_b)\left(1+\alpha_b\int_1^\infty g(t)^2\,\frac{\dd t}{t}\right).
\]
At $\alpha=\alpha_b>0$, rearranging and using $C_\alpha=b$ gives
\[
 \int_1^\infty g(t)^2\,\frac{\dd t}{t}
 \ge \frac{1}{\alpha}\left(\frac{b^2}{2I_1}-1\right)
 =\frac{I_2}{E_\alpha}.
\]
The normalized weight $g_\alpha/\sqrt{E_\alpha}$ attains equality.
At $\alpha_b=0$ both outer quantities in the Cauchy--Schwarz bound
equal $\log2$. Equality and the positive first constraint force
$g(t)=1/((2t-1)\sqrt{\log2})$ almost everywhere. Consequently
\[
 d(b)=4\kappa_{\alpha_b},\qquad d(C_*)=d_* .
\]
For $b<C_*$ the last derivative above also gives
\[
 \frac{d(b)}{b^2}=\frac{I_2(\alpha_b)}{I_1(\alpha_b)^2}
 <\frac{I_2(0)}{I_1(0)^2}=\frac{d_*}{C_*^2}.
\]

\subsection{Prime weights and interval restrictions}
Let $\alpha$ vary in a fixed compact subinterval of $[0,\infty)$.
Keep the amplitude $2/5\le c\le1$ free for now. Cases A and B will
use $c=\vartheta$. In case G we will take $c=1-C/L$ after estimating
the two matrix errors. The uniform lower bound on $c$ keeps the bin
masses of the stated order and gives $-\log c=O(1)$.
Take $P_0$ to be a sufficiently large fixed multiple of $V/L$.
Use the primes in
\[
 \pp_i=[P_0\e^i,P_0\e^{i+1})\cap\{\text{primes}\},
 \qquad i\in\mathbb Z,\quad 0\le i<\lfloor\ell^2\rfloor.
\]
Write $\pp$ for their union. Put $t_p=\log p/\ell$ and
\[
 r_p=c\,g_\alpha(t_p)\sqrt{\frac{V}{2p\ell E_\alpha}},
 \qquad u_p=r_p/\sqrt p,\qquad
 \Sigma_i=\sum_{p\in\pp_i}r_p^2,\qquad \Sigma=\sum_i\Sigma_i .
\]
Since $E_\alpha$ is bounded away from zero and $g_\alpha(t_p)\le1$,
we can choose the multiple above so that
$r_p^2\le V/(2P_0\ell E_\alpha)\le1/64$ for all large $T$.
Extend $r$ multiplicatively to squarefree products of these primes,
with $r(1)=1$ and $r(n)=0$ elsewhere. All prime sums and products
associated to these weights are over $\pp$. The estimates are
uniform over the stated ranges of $\alpha$ and $c$.
\begin{lemma}\label{le:primes}
We have
\begin{align}
 2\sum_p u_p&=c C_\alpha\sqrt{V/\ell}+O(Y/L),&
 \Sigma&=c^2\kappa_\alpha V/\ell+O(V/L^2),\label{eq:prime}\\
 \sum_p r_p^2\log p&=\frac{c^2V}{4}(1+2\kappa_\alpha)+O(V/L),&
 \sum_p r_p^2(\log p-\ell)&=\frac{c^2V}{4}(1-2\kappa_\alpha)+O(V/L).\notag
\end{align}
In addition,
\begin{align}
 V/L^5&\ll\Sigma_i\le\Sigma\ll V/L,&
 \sum_p u_p\log p&\ll\sqrt{VL}\log L,\label{eq:mass}\\
 \sum_p(r_p^3+r_p^4)&\ll V/L^2,&
 \sum_p u_p r_p^2&\ll Y/L,\quad
 \sum_p(u_p^2+u_p/p)\ll 1/L.\notag
\end{align}
\end{lemma}
\begin{proof}
The prime number theorem with its classical remainder gives, uniformly for
$x\ge P_0$,
\[
 \sum_{P_0\le p<x}\frac1p=\log\frac{\log x}{\log P_0}+O(L^{-3}).
\]
Each of $g_\alpha,g_\alpha^2,tg_\alpha^2,(t-1)g_\alpha^2$ has uniformly
bounded variation on $[1,\infty)$ and is $O(1/t)$ there.
For any of these functions $f$, partial summation gives
\[
 \sum_{p\in\pp}\frac{f(t_p)}p
 =\int_1^\infty f(t)\frac{\dd t}t+O(1/L).
\]
Indeed, in the variable $t=(\log x)/\ell$ the lower endpoint is
$1+O(1/L)$ and the upper endpoint is $\asymp L$. The two omitted
integrals are $O(1/L)$ by the bound $|f(t)|/t\ll t^{-2}$.
This yields \eqref{eq:prime}, since
\[
 \int_1^\infty tg_\alpha(t)^2\frac{\dd t}{t}=\frac{E_\alpha+I_2}{2},\qquad
 \int_1^\infty (t-1)g_\alpha(t)^2\frac{\dd t}{t}=\frac{E_\alpha-I_2}{2}.
\]
The same prime number theorem on each interval gives
$\sum_{p\in\pp_i}1/p\asymp1/(\log P_0+i)$. Since $t_p\ll L$,
$\Sigma_i\gg(V/L)L^{-2}/(\log P_0+i)\gg V/L^5$.
The bound for $\sum_p u_p\log p$ uses
$t_p/(2t_p-1+\alpha)\le1$ and $\sum_p 1/p\ll\log L$.
The remaining bounds follow from $r_p\ll Y/\sqrt p$, $u_p\ll Y/p$
and $\sum_{p\ge P_0}p^{-s}\ll_s P_0^{1-s}/\log P_0$ for fixed $s>1$.
\end{proof}

\subsection{Height and cardinality}
Let $\ssset$ consist of squarefree products of primes in $\pp$ with at most
$N_i=\lfloor(1+1/L)\Sigma_i\rfloor$ factors from each $\pp_i$. Put
$K=\max\ssset$. Then
\begin{equation}\label{eq:budget}
 \log K\le\frac{c^2V}{4}(1+2\kappa_\alpha)+O(V/L),\qquad
 \log|\ssset|\le\frac{c^2V}{4}(1-2\kappa_\alpha)+O(V/L).
\end{equation}
Use the nonnegative costs $w(p)=\log p$ and
$w(p)=-\log r_p^2=\log p-\ell+2\log(2t_p-1+\alpha)+O(1)$.
Each varies by $O(1)$ within a given interval. For $n\in\ssset$,
\[
 \sum_{p\mid n}w(p)
 \le(1+1/L)\sum_i\Sigma_i\max_{p\in\pp_i}w(p)
 \le(1+1/L)\left(\sum_p r_p^2 w(p)+O(\Sigma)\right).
\]
The first cost gives the height bound by \eqref{eq:prime}. For the
second, partial summation as above gives
$\sum r_p^2\log(2t_p-1+\alpha)\ll V/L$, since
$g_\alpha(t)^2\log(2t-1+\alpha)$ has uniformly bounded variation and
is $O(1/t)$. Thus $-\log r(n)^2\le c^2V(1-2\kappa_\alpha)/4+O(V/L)$ on $\ssset$.
Summing the resulting lower bound for $r(n)^2$ and using
$\sum_{n\in\ssset}r(n)^2\le\prod_p(1+r_p^2)\le\e^\Sigma$ gives
the cardinality bound.
In particular $K^2\le T^{0.74}$ for large $T$, since
$1/2+\kappa_\alpha\le1/2+\kappa_0=1/(2\log2)$.
The lower cutoff $P_0\asymp V/L$ gives the saving of $\ell$ per prime
in the second cost, up to a term of bounded weighted average.

\subsection{The resonator and its complete products}
Define the real even polynomial
\begin{equation}\label{eq:res}
 R(t)=\sum_{\substack{m,n\in\ssset\\(m,n)=1}}r(m)r(n)(m/n)^{-it}.
\end{equation}
Set
\[
 \ddc=\prod_{p\in\pp}(1+2r_p^2),\qquad
 \bb=\prod_{p\in\pp}(1+2r_p^2+2u_p+u_p^2).
\]
Since the fractions are reduced, the squared coefficient norm of $R$
is at most $\ddc$. By Lemma~\ref{le:primes},
\begin{equation}\label{eq:gain}
 \log\ddc=2\Sigma+O(V/L^2),\qquad
 \log(\bb/\ddc)=c C_\alpha\sqrt{V/\ell}+O(Y/L).
\end{equation}
Indeed the logarithm of each factor of $\bb/\ddc$ is
$2u_p+O(u_p^2+u_pr_p^2)$. This estimate allows individual $r_p$ of
fixed size. We keep the diagonal factor $\ddc$ in both moments, since
$\Sigma$ is much larger than $Y$.

\Needspace{12\baselineskip}
\section{Resonator matrices and their Euler products}\label{sec:products}
\subsection{Matrix coefficients and the choice of amplitude}\label{sec:matrix}
For the coefficients of $|R(t)|^2$ put
\[
 b^0_{km}=\sum_{\substack{ab'=k,\ ba'=m\\(a,b)=(a',b')=1\\
                   a,b,a',b'\in\ssset}} r(a)r(b)r(a')r(b'),
 \qquad f(n)=\sum_{\substack{ab=n\\a,b\in\ssset}}r(a)r(b).
\]
Then $|R(t)|^2=\sum b^0_{km}(m/k)^{it}$ and $b^0_{km}\le f(k)f(m)$.
This convolution satisfies
\[
 \|f\|_1\le |\ssset|\sum_{a\in\ssset}r(a)^2\le |\ssset|\e^\Sigma,\qquad
 \|f\|_2^2\le\max_{n\le K^2} d_2(n)\left(\sum_{a\in\ssset}r(a)^2\right)^2
 \le \e^{O(V/L)},
\]
by Cauchy--Schwarz and \eqref{eq:div}. Use $N=K^2$, $\beta=1/4$
and $M_0=12$. For the continuous moment fix a nonnegative
$W_+\in C_c^\infty((1/16,M+5))$ with $W_+\ge1$ on $[1/8,M+4]$.

\head{Case G}
Under GRH, for every matrix dominated in modulus by a fixed multiple of
$b^0_{km}$, \eqref{eq:budget} bounds the absolute errors in
Propositions~\ref{pr:mean} and~\ref{pr:second} by
\begin{equation}\label{eq:saving}
 \sqrt T K|\ssset|\exp(O(V/L))
 \le \exp\!\left((1+c^2)V/2+O(V/L)\right)
 \le T\exp(-V/L).
\end{equation}
The estimate preceding the last inequality holds uniformly for
$2/5\le c\le1$ and $\alpha$ in the chosen compact interval.
For the last inequality set $c=1-C/L$, choosing $C$ to exceed both
implied constants in the exponent by at least $2$.
Indeed $(1+c^2)V/2=V-CV/L+C^2V/(2L^2)$.
Take $T$ sufficiently large after fixing $C$.

\head{Cases A and B}
We take $c=2/5$ and $3/5$, respectively, with $0\le\alpha\le L^{-1/3}$.
Section~\ref{sec:rh} supplies the requisite moment estimates under RH
in these two cases.

In all three cases $c=\vartheta+O(1/L)$, so \eqref{eq:gain} and
\eqref{eq:prime} give
\begin{equation}\label{eq:sharp}
 \log(\bb/\ddc)=\vartheta C_\alpha\sqrt{V/\ell}+O(Y/L),\qquad
 \Sigma=\vartheta^2\kappa_\alpha V/\ell+O(V/L^2).
\end{equation}

As before $m/k=h/q$ in lowest terms. For a function $G$ of $h,q$ write
\[
 \langle G\rangle=\sum_{k,m}\frac{b^0_{km}}{\sqrt{hq}}G(h,q),
 \qquad D_p^*=1+2r_p^2 .
\]
Thus the weights for the shifted resonator in \eqref{eq:moment} are
$b^0_{km}$. For $|z|\le 12/V$ we also use $b^0_{km}(m/k)^{-z}$
to keep the resonator fixed at $\gamma$. These satisfy \eqref{eq:major} after multiplication of $f$ by a fixed constant, since $|\log(m/k)|\le V$.

\subsection{Local calculation and removal of the restrictions}\label{sec:local}
Formally setting $j=1$, $s=1/2$ and $a_p=-r_p$ in \cite[(4.8)]{dwwz}
gives the local factor of $\bb$. Our weights need not tend uniformly
to zero as in \cite[(2.6)]{dwwz}, so we justify truncation here
unconditionally. Each prime occupies at most one coordinate of each
pair $(a,b)$ and $(a',b')$. With $1/\sqrt{hq}$ the nine states give
\[
\begin{array}{c|ccccc}
  v_p(h/q)&-2&-1&0&1&2\\ \hline
  \text{weight}&u_p^2&2u_p&D_p^*&2u_p&u_p^2
\end{array}
\]
For exponent zero the possible states are that $p$ occurs nowhere,
in $a,a'$, or in $b,b'$. For any one of the four
coordinates, just one of the two diagonal states of weight $r_p^2$
contains that coordinate. In particular both $q=p$ and $q=p^2$ occur.
Since $P_z(p^2)=P_z(p)$, the local calculation and the truncation
estimate below give, uniformly for $z$ in \eqref{eq:range} with $M_0=12$
and for some $c_0>0$,
\begin{align}
 \langle\one_{q=1}\rangle&=\bb+O(\ddc\exp(-c_0V/L^7)),\label{eq:B0}\\
 \langle h^zP_z(q)\rangle&=
 \prod_{p\in\pp}\big[D_p^*+2u_p(p^z+P_z(p))
       +u_p^2(p^{2z}+P_z(p))\big]+o(\ddc).
 \label{eq:Cz}
\end{align}
For the fixed resonator the second average becomes
$\langle q^zP_z(q)\rangle$, with local factor
\[
 D_p^*+2u_p(1+p^zP_z(p))+u_p^2(1+p^{2z}P_z(p)).
\]
The product gives this average up to an absolute error $o(\ddc)$ on
the small disk, the only range in which we use it.

We justify the completion of the products simultaneously. The absolute
mass at a prime outside the zero-exponent states is
$O(u_p+u_p^2)$ in all three cases. In fact $p^{|\Real z|}=O(1)$
even at the upper cutoff and $P_z(p)$ is bounded.
For a fixed coordinate, give each prime from $\pp_i$ in that coordinate
a factor $\e^v$ with $v=1/(2L)$. On failure of its cap the product of
these factors exceeds $\exp(v(1+1/L)\Sigma_i)$, even with the floor in
$N_i$. In $\pp_i$ the sum of the absolute tilted contributions per prime is at most
\[
 D_p^*+r_p^2(\e^v-1)+O(u_p+u_p^2),
\]
since just one occupied diagonal state uses this coordinate.
Outside $\pp_i$ omit the middle term. After division by $\ddc$, the
logarithm of the resulting upper bound is at most
\begin{align*}
 (\e^v-1-(1+1/L)v)\Sigma_i+O\Big(\sum_p u_p\Big)
 &=\Big(-\frac{3}{8L^2}+O(L^{-3})\Big)\Sigma_i+O(Y)\\
  &\le -\Sigma_i/(4L^2)
\end{align*}
for large $T$, since $\Sigma_i\gg V/L^5$ by \eqref{eq:mass} and
$Y=o(V/L^7)$. Summing over the four
coordinates and $O(L^2)$ intervals proves \eqref{eq:B0} and
\eqref{eq:Cz} as well as the formula for the fixed resonator. Restricting the same
calculation to the diagonal gives squared coefficient norm
$(1+o(1))\ddc$ for $R$.

\subsection{Uniform control of the polar terms}
The terms with a von Mangoldt weight satisfy
\begin{equation}\label{eq:smallterms}
 \langle\one_{q=1}(\log h+|D_{-z}(h)|)\rangle+
 \langle |J_z(q)|\rangle\ll\bb \sum_p u_p\log p=o(\bb V).
\end{equation}
In fact $|D_{-z}(h)|\ll\log h$ on the truncated support.
For $\log h$ mark one prime in the product for $\bb$ and sum its local
weight $(2u_p+2u_p^2)\log p$. For $J_z(q)\ne0$, the denominator $q$
must be a prime or prime square, with local weight $2u_p$ or $u_p^2$ and
$|J_z(q)|\ll\log p$. The remaining primes contribute at most
$\bb$. A bounded multiplier $(m/k)^{-z}$ does not change the estimate.

On $|z|\le 12/V$, each local factor in \eqref{eq:Cz} and its fixed
version differs from that of $\bb$ by $O(|z|u_p\log p)$.
Since $|z|\sum_p u_p\log p=o(1)$, both averages equal
$(1+o(1))\bb$. Also $|h^{-z}-1|\ll |z|\log h$ on the truncated
support, so \eqref{eq:B0} and \eqref{eq:smallterms} give
$\langle\one_{q=1}h^{-z}\rangle=(1+o(1))\bb$.
For imaginary $z$ throughout the larger range we have
\begin{equation}\label{eq:Cbig}
 \left|\langle h^{i\delta}P_{i\delta}(q)\rangle\right|\le (1+o(1))\bb .
\end{equation}
Indeed $p^z+P_z(p)=1+(p^z-p^{-z})+O(1/p)$ and the parenthesized term
is purely imaginary. The modulus of the local factor divided by
$D_p^*+2u_p+u_p^2$ is therefore at most
$1+O(u_p^2+u_p/p)$. By Lemma~\ref{le:primes},
$\sum_p u_p^2=o(1)$ and
$\sum_p u_p/p\le P_0^{-1}\sum_p u_p=o(1)$. This estimate uses the
two directions of the rational twist together.

\Needspace{15\baselineskip}
\section{Mean values for shorter resonators under RH}\label{sec:rh}
The general bounds in Section~\ref{sec:average} use GRH. For cases A
and B we only need two particular matrices in the discrete mean and
a family of matrices in the continuous mean. In this section $c=\vartheta$
and $0\le\alpha\le L^{-1/3}$, so $\alpha=o(1)$ uniformly.

\begin{proposition}\label{pr:rh}
Assume RH and choose case A or B of Theorem~\ref{th:main}. Use the weights
$W$ of Section~\ref{sec:smoothed} and the resonator of Section~\ref{sec:matrix}.
For $b_{km}=b^0_{km}(m/k)^{-\omega}$, the identity \eqref{eq:moment} holds
with its error replaced by $o(TV\bb)$ in each of the following settings.
\[
 \begin{aligned}
 (z,\omega)&=(i\delta,0) &&\text{for nonzero $\delta$ in the chosen shift range},\\
 \omega&=z &&\text{for complex $z$ with $0<|z|\le12/V$}.
 \end{aligned}
\]
On the overlap the estimate holds separately for both matrices.
For any fixed test function as in Proposition~\ref{pr:second}, the
identity \eqref{eq:continuous} holds with its error replaced by $o(T)$
for every matrix bounded in modulus by a fixed multiple of $b^0_{km}$.
Both errors are uniform in the indicated parameters.
\end{proposition}

\subsection{Height and support of the shorter resonators}\label{sec:short}
We prove Proposition~\ref{pr:rh} in stages. We average the new vertical
line over $\sigma\in I$. For every crossed zero $w$ of a primitive
nonprincipal $L$-function, its distance from the line $\Real w=1$ satisfies
$u=1-\Real w\le 1-\min I+12/V<U$ for large $T$.
\begin{center}
\begin{tabular}{@{}ccccccc@{}}
\toprule
Case & $\theta$ & $\nu$ & $I$ & $U$ & $b$ & $\eta$\\ \midrule
A& .116& .023 & $[.869,.870]$ & .133 & 3 & .025\\
B& .260& .051 & $[.708,.710]$ & .295 & 1.65 & .115\\
\bottomrule
\end{tabular}
\end{center}
For $f(m)>0$, let $m_>$ denote the part of $m$ supported on primes
with $t_p>b$. We claim
\begin{equation}\label{eq:rh-budget}
 N\le T^\theta,\quad \|f\|_1\le T^\nu,\quad
 m_>\le T^\eta,\quad \sum_m f(m)m^{-1/2+U}\le T^{\eta U+o(1)} .
\end{equation}
By \eqref{eq:budget} and Section~\ref{sec:matrix}, since $\alpha=o(1)$,
the limiting upper exponents for $N$ and $\|f\|_1$ are
$c^2/(2\log2)$ and $c^2(1-1/(2\log2))/2$, respectively.
For two coordinates in $\ssset$
the logarithmic height above $b$, divided by $V$, is at most
\[
 \frac{c^2}{\log2}\int_b^\infty\frac{\dd t}{(2t-1)^2}+o(1)
 =\frac{c^2}{2(2b-1)\log2}+o(1)<\eta .
\]
This follows by restricting the proofs of \eqref{eq:prime} and
\eqref{eq:budget} to the corresponding
bins, including the bin meeting $b$, of width $1/\ell$ in $t$.
Similarly the primes with $t_p\le1.05$ contribute at most
$c^2(1-1/1.1)/(2\log2)+o(1)$ in these units.
For the last bound in \eqref{eq:rh-budget}, extract $m_>^U$ and complete both
coordinates. The logarithm of the residual bound is
$O(\sum_{t_p\le b}u_p p^U+\sum_{t_p>b}u_p)=O(Y V^{bU})=o(V)$
since $bU<1/2$ in both cases. Here $u_p=r_p/\sqrt p$.

\subsection{Bounds on the shifted contours}
Both discrete matrices satisfy $|b_{km}|\ll b^0_{km}$ since
$|\omega|\le12/V$. The initial contour and stationary phase errors
in Lemma~\ref{le:contour} and in the proof of
Proposition~\ref{pr:second} total $O(T^{1/2+\theta/2+\nu+o(1)})$
by the norm bounds in Section~\ref{sec:matrix}. This is $o(T)$ in either case.
Those reductions require at most RH for $\zeta$.

For each $l\mid q$, $Q=q/l$, use the character expansion
\eqref{eq:F}--\eqref{eq:mellin}. In the continuous integral the
transform is that of the fixed test function, and the series is the
one in the proof of Proposition~\ref{pr:second}.
On each rectangle $s=\sigma+it$ with $\sigma\in I$
and $n\le t\le n+1$, $n\in\mathbb Z$, one has
\begin{equation}\label{eq:rh-means}
 \sum_{\psi\bmod Q}\sup |L(s,\psi)|^2
 \ll Q (1+|n|)^C V^C,\qquad
 \iint \left|\frac{L'}{L}(s+z,\psi)\right|\dd\sigma\dd t
 \ll V+\log(2+|n|).
\end{equation}
Here $C$ in a polynomial bound may change. For primitive characters of
conductor $d>1$, Gauss expansion and a geometric sum give the
P\'olya--Vinogradov bound \cite{pv} for any $x\ge1$,
\[
 \left|\sum_{m\le x}\chi(m)\right|
 \ll d^{-1/2}\sum_{j=1}^{d-1}\frac d{\min(j,d-j)}\ll\sqrt d\log(2d).
\]
For the induced character modulo $Q$, M\"obius inversion costs at
most $d_2(Q/d)\ll\sqrt{Q/d}$. Hence for nonprincipal $\psi$, truncating
at $Q$ gives a tail $O((1+|n|)Q^{1/2-\sigma}\log(2Q))$ by partial summation.
The squared supremum of the polynomial
is bounded by a constant times the integrals of the squares of the polynomial
and its first derivatives in each variable, including the mixed derivative.
This follows by the one-dimensional Sobolev inequality twice.
Orthogonality on $1\le m\le Q$ then gives the first bound since
$\sum_{m\ge1}(1+\log m)^4 m^{-2\min I}<\infty$. The principal character
is covered by polynomial growth of $\zeta$ away from its pole and
$\prod_{p\mid Q}(1+p^{-\min I})\le d_2(Q)\ll\sqrt Q$.

For the second bound use the local partial fraction formula for the primitive
character \cite[Chs.~12, 16]{dav}. In a fixed strip here the sum over zeros
within one unit of the height has $O(\log(2Q(2+|n|+|\Imag z|)))$ terms,
counted with multiplicity, with a remainder of the same order.
Each reciprocal distance has bounded area integral. Omitted Euler factors
cost $O(\log(2Q))$ and the possible pole at $1$ stays away from the rectangle.

First truncate at finite height and shift to a common line $\sigma\in I$.
Average these finite identities over $I$ with measure $\dd\sigma/|I|$,
omitting the null set of lines through poles. For fixed $T,z$ only
finitely many characters occur. The local zero count lets us choose
upper and lower truncation heights tending to infinity in modulus,
at distance $\gg_{T,z}1/\log(2+|t|)$ from all shifted zero ordinates.
On these horizontal segments the partial fraction formula bounds the
logarithmic derivative by $O_{T,z}(\log^2(2+|t|))$. The remaining
factors apart from the Mellin transform grow at most polynomially,
and the multiplicities are $O_{T,z}(\log(2+|t|))$. Rapid Mellin decay
therefore removes the horizontal integrals and yields absolute
convergence of the residue sums. For the new vertical integrals we pass
to the limit \emph{after} averaging. The area estimates below give
absolute integrability in $(\sigma,t)$, which suffices by Fubini.

In the first moment, the finite terms inside the parentheses of \eqref{eq:F}
are $O(V)$ here. Use \eqref{eq:rh-means}, followed by
$\sum_\psi |a_Q(\psi)|\sup|L|\le(\sum_\psi\sup|L|^2)^{1/2}$.
For the second moment the series is $L(s,\psi)^2$ times a product
bounded by $d_2(l)^2$ as in the proof of Proposition~\ref{pr:second}.
For the principal character $a_Q(\psi_0)=\mu(Q)/\varphi(Q)$, including $Q=1$.
For all characters $|a_Q(\psi)|\le\sqrt Q/\varphi(Q)=Q^{-1/2}T^{o(1)}$
by the induced Gauss sum formula below. Thus both character sums cost at
most $\sqrt Q\,T^{o(1)}$ after integration. For example, for $F_{l,\psi}$
in \eqref{eq:F}, taking both the integral and the supremum over the
rectangle in \eqref{eq:rh-means} gives
\begin{align*}
 \sum_\psi |a_Q(\psi)|\iint |F_{l,\psi}(s,z)|\dd\sigma\dd t
 &\ll (V+\log(2+|n|))\sum_\psi |a_Q(\psi)|\sup|L(s,\psi)|\\
 &\ll \sqrt Q\,V^C(1+|n|)^C .
\end{align*}
The smooth transform absorbs the polynomial in $|n|$. The area average
avoids any pointwise estimate for the logarithmic derivative near a zero.

Since $Q\le q\le k$, $q/h=k/m$ and $1-\min I<U$, we have
\[
 \sqrt Q\,(q/h)^{\sigma-1/2}\le k^\sigma m^{1/2-\sigma}
 \le k^{\max I}m^{-1/2+U}.
\]
Thus \eqref{eq:rh-budget} bounds the total contribution of the new lines by
\[
 T^{\max I+o(1)}\sum_{k,m} f(k) f(m) k^{\max I}m^{-1/2+U}
 \le T^{(1+\theta)\max I+\nu+\eta U+o(1)}=o(T).
\]
The fixed parts of the exponents are $.997245$ and $.979525$, respectively.
Divisor sums cost $T^{o(1)}$ by \eqref{eq:div}. This proves the
continuous assertion of Proposition~\ref{pr:rh}, since only the
principal series can contribute a pole. For the first moment RH
ensures that the principal terms give exactly the residues computed
in Proposition~\ref{pr:mean}. We next bound the remaining residues.

\Needspace{10\baselineskip}
\subsection{Grouping residues by primitive character}\label{sec:regroup}
Call $d>1$ admissible if $d\mid q$ for some $k,m$ with $b^0_{km}>0$.
Then $d\le T^\theta$. For primitive $\chi$ of conductor $d$ let $w$
be a zero of $L(\cdot,\chi)$ of multiplicity $m_w$, and put $s=w-z$.
Throughout the shift $\Real(s+z)>0$, so omitted Euler factors at $s+z$
are nonzero and the finite correction in \eqref{eq:F} is regular.
Each inducing modulus thus gives the same crossing weight
$|I\cap(-\infty,\Real s)|/|I|$, with $0\le u=1-\Real w\le U$ at a crossing.
For $\psi$ modulo $Q=dj$ induced by $\chi$,
\[
 a_Q(\psi)=\chi(\sg)\tau(\overline{\chi})\frac{\mu(j)\overline{\chi}(j)}{\varphi(Q)},\qquad
 L(s,\psi)=L(s,\chi)\prod_{p\mid j}(1-\chi(p)p^{-s}).
\]
Here $\sg$ is the sign in Section~\ref{sec:smoothed}. Insert
$\sum_{v\mid(j,n)}\mu(v)$ in the Gauss sum and put $n=va$.
Summing over lifts of $a\bmod d$ gives $\sum_{b\bmod j/v}e(\sg b/(j/v))$.
Only $v=j$ survives, with the factor $\overline\chi(j)$.

The residue of $-L'/L$ at $w$ is $-m_w$. With the minus sign in
\eqref{eq:basic} this gives, apart from the crossing weight,
\begin{equation}\label{eq:rh-res}
 m_w X^s\widehat W_\lambda(s)L(s,\chi)\chi(\sg)
 \frac{\tau(\overline{\chi})}{\sqrt d}\,d^{s-1} H_\chi(w),
\end{equation}
where, with $s=w-z$ also for variable $w$,
\begin{align*}
 H_\chi(w)&=\frac{d^{3/2}}{\varphi(d)}
 \sum_{\substack{k,m\\d\mid q}}\frac{b^0_{km}(h/q)^{-\omega}}{\sqrt{hq}}\,
 \chi(h)h^{1-s}\prod_{\substack{p\mid q\\p\nmid d}} W_p(s),\\
 W_p(s)&=\frac{1-\overline{\chi}(p)p^{s-1}}{1-1/p}.
\end{align*}
Here $m/k=h/q$ is reduced as before. The Gauss sum
$\tau(\overline\chi)=\sum_{a\bmod d}\overline\chi(a)e(a/d)$ has modulus $\sqrt d$.
In \eqref{eq:mellin}, $\psi(h)=\chi(h)$ and
$(q/h)^{s-1/2}l^{-s}=h^{1-s}Q^s/\sqrt{hq}$. For each $h,q$ use
\[
 \sum_{j\mid q/d}\frac{(dj)^s\mu(j)\overline\chi(j)}{\varphi(dj)}
 \prod_{p\mid j}(1-\chi(p)p^{-s})
 =\frac{d^s}{\varphi(d)}
 \prod_{\substack{p\mid q\\p\nmid d}}W_p(s).
\]
Only squarefree $j$ coprime to $d$ survive. For $p\nmid d$ the factor is
$1-\overline\chi(p)p^s(1-\chi(p)p^{-s})/(p-1)=W_p(s)$.
Primes in $d$ contribute no factor even when $p\parallel d$ and $p^2\mid q$.
If $L(s,\chi)=0$, the apparent pole is removable and \eqref{eq:rh-res} vanishes.

\head{A bound with a conductor weight}
Every admissible $d$ is cube-free, since $q\mid k$ and $k$ is the
product of two squarefree integers. For all cube-free $d$ supported on
$\pp$ put $w_d=\prod_{p^a\parallel d}(3r_p)^a$. We claim
\begin{equation}\label{eq:rh-interp}
 |H_\chi(w)|\ll \bb w_d T^{(\eta+o(1))u},\qquad 0\le u\le U.
\end{equation}
Hold $z$ and $\omega$ fixed and vary $w$ alone, with $u=1-\Real w$.
On $\Real w=1$, complete the Euler product as in Section~\ref{sec:local}.
For $p\nmid d$ the factor is
\[
 D_p^*+2u_p\big(\chi(p)p^{1-s-\omega}+p^\omega W_p(s)\big)
 +u_p^2\big(\chi(p)^2p^{2(1-s-\omega)}+p^{2\omega}W_p(s)\big).
\]
Since $\Real\omega=\Real z$, we have $\Real(s+\omega)=1$ on this edge and
\[
 p^\omega W_p(s)=
 \frac{p^\omega-\overline{\chi(p)p^{1-s-\omega}}}{1-1/p}.
\]
Thus for $|\omega|\le12/V$ the first parenthesis equals
$1+2i\Imag(\chi(p)p^{1-s-\omega})+O(1/p+(\log p)/V)$.
Squaring the modulus, we bound the ratio to $D_p^*+2u_p+u_p^2$
in modulus by $1+O(u_p^2+u_p/p+u_p\log p/V)$.
By \eqref{eq:mass} these errors sum to $o(1)$, so the product away
from $d$ has modulus at most $(1+o(1))\bb$.
For $p^a\parallel d$ only denominator exponents at least $a$ survive.
The factor and the corresponding bound for the sum of moduli are
\[
 \frac{p^{a/2}}{1-1/p}
 \big(2u_p p^\omega\one_{a=1}+u_p^2 p^{2\omega}\big),
 \qquad
 \frac{p^{a/2}}{1-1/p}\big(2u_p\one_{a=1}+u_p^2\big)
 \e^{24\log p/V}\le(3r_p)^a.
\]
This allows the additional factor $\e^{1/(2L)}$ on states occupying any
one prescribed coordinate, since $p\ge P_0\to\infty$ and $\log p=O(L^2)$.
For a failed bin cap tilt that coordinate by $v=1/(2L)$ as in the proof of \eqref{eq:B0}.
At primes outside $d$ the sum of moduli in the bin is at most
$D_p^*+r_p^2(\e^v-1)+O(u_p+u_p^2)$ per prime. Outside the bin omit
the middle term. Hence after division by $\ddc w_d$ each tail costs at most
\[
 \exp\big((\e^v-1-(1+1/L)v)\Sigma_i+O(Y)\big)
 \le\exp(-\Sigma_i/(4L^2))
\]
for large $T$ by \eqref{eq:mass}. Omitting primes in $d$ can only
decrease the positive tilt cost. Summing over the four
coordinates and $O(L^2)$ bins proves the bound on the right edge.

On $\Real w=1-U$ first extract $h_>^U\le m_>^U\le T^{\eta U}$ on the
restricted support, since $h\mid m$. Complete in absolute value. The factors at primes of $d$
satisfy the same bound as above. Elsewhere $W_p(s)=O(1)$ and the
factors cost at most $D_p^*+O(u_p p^{U\one_{t_p\le b}}+
u_p^2p^{2U\one_{t_p\le b}})$. Since $u_p p^U\ll Yp^{-1+U}=o(1)$,
their product is $\le\ddc\exp(o(V))$ by the argument for \eqref{eq:rh-budget}.
The finite sum $H_\chi$ is entire and bounded on this strip for fixed
data. For $0\le u\le U$, the three-lines theorem gives
\[
 |H_\chi(w)|\le(C\bb w_d)^{1-u/U}
 \left(\ddc w_d T^{\eta U+o(1)}\right)^{u/U}.
\]
As $\ddc\le\bb$, this proves \eqref{eq:rh-interp}. In particular the $o(1)$ in
the exponent is multiplied by $u$, even for a zero very close to the
line $\Real w=1$.

\head{Size of one residue}
We use the unconditional Weyl bound of Petrow and Young
\cite[Theorem 1.1]{py}, $L(1/2+it,\chi)\ll_\eps(d(2+|t|))^{1/6+\eps}$.
On $\Real s=1$ the elementary bound is $O((1+|t|)\log(2d))$ by cutting
at $d$ and using periodicity. Interpolate after division by $(s+2)^2$,
taking $\eps=.001$. For $1\le\Real s\le1+12/V$ use the same elementary
bound. As $|\Real z|\le12/V$, this gives
\[
 |L(w-z,\chi)|\ll(2+|\Imag(w-z)|)^2\log(2d)\,d^{.35u}.
\]
In this interpolation the conductor exponent is at most
$2(1/6+.001)(u+12/V)$. The term involving $12/V$ costs a bounded
factor, and $|d^{s-1}|\ll d^{-u}$. Since $|X^s|/T\ll T^{-u}$ and the
Gauss sum has modulus $\sqrt d$, for any fixed $J>0$ we obtain
\begin{equation}\label{eq:rh-each}
 \frac{|\text{term in \eqref{eq:rh-res}}|}{m_w T\bb}
 \ll_J (1+|\Imag s|)^{-J}
 \log(2d)\,w_d\, T^{-(1-\eta-o(1))u}d^{-.65u}.
\end{equation}
Sum \eqref{eq:rh-res} once per distinct pair $(\chi,w)$, retaining
$m_w$ and bounding the crossing weight by one.
For $|\Imag s|>T^{.01}$ take $J=101$. There are $O(T^{2\theta})$
characters and $O_M(V+\log(2+|\Imag s|))$ zeros per character per unit
interval. Summing the decay in \eqref{eq:rh-each} with $w_d\le1$ gives
$O_M(T^{2\theta-1}V^2)=o(1)$ in units of $T\bb$.

\subsection{A local zero count and a weighted large sieve}\label{sec:rh-density}
Fix a unit interval $[t_0,t_0+1)$ meeting $|t-\Imag z|\le T^{.01}$
and a dyadic block $F/2<d\le F$ with $2\le F\le T^\theta$.
Write $r=\log F/V$ and fix $0\le v\le U$. Sum over primitive
nonprincipal characters $\chi$ of conductor $d$ in this block and
their distinct zeros $w$ in the given interval with $0\le u\le v$.
We include the multiplicity $m_w$ explicitly. Put
\[
 P=T^{.001},\qquad
 Z=\begin{cases}(TF)^{.46}&\text{in A},\\ T^{.43}&\text{in B}.\end{cases}
\]
We first prove the unweighted estimate
\begin{equation}\label{eq:rh-rough}
 \sum_{\chi,w}m_w\ll V^{O(1)}\max(Z,F^4)^{2v}.
\end{equation}

\head{Detection}
Put $a(n)=\sum_{m\mid n,\,m\le P}\mu(m)$. At a zero $w$ as above,
Mellin inversion gives
\[
 \sum_{n\ge1}a(n)\chi(n)n^{-w}\e^{-n/Z}
 =\frac1{2\pi i}\int_{(2)}L(w+\xi,\chi)
 \bigg(\sum_{m\le P}\frac{\mu(m)\chi(m)}{m^{w+\xi}}\bigg)
 \Gamma(\xi) Z^\xi\dd\xi .
\]
Move to $\Real\xi=u-1/2$. The zero of $L$ cancels the pole of $\Gamma$.
By \cite[Theorem~1.1]{py} and the exponential decay of $\Gamma$, the
new integral is $\ll Z^{u-1/2}\sqrt P\,(F(2+|t_0|))^{1/6+.0001}$.
Here $|t_0|\le|\Imag z|+T^{.01}+1$, which is $\ll_M T$ in A and
$\ll T^{1/4}$ in B. The integral is $o(1)$ uniformly, since
\[
 .46(.5-.133)>1/6+.0001+.0005,\qquad
 .43(.5-.295)>(.260+.25)(1/6+.0001)+.0005 .
\]
The $n=1$ term tends to one and $a(n)=0$ for $1<n\le P$. Since $|a(n)|\le n$,
the tail beyond $ZV^2$ is $\ll \e^{-V^2/2}\sum_{n\ge1}n\e^{-n/(2Z)}=o(1)$.
The sum over $P<n\le ZV^2$ thus has modulus at least $1/2$ for large $T$.
Split it into blocks $H<n\le\min(2H,ZV^2)$, $H=2^jP<ZV^2$, $j\ge0$.
There are at most $V$ blocks since $\log Z\le .46(1+.116)V<V\log2$.

\head{Raising a block to a power}
Let $B_H(w,\chi)$ be the sum on one such block. It detects $w$ if
$|B_H(w,\chi)|\ge1/(2V)$. Every zero is detected by at least one block.
For any integer $1\le k\le520$ we have $B_H(w,\chi)^k=\sum_{H^k<n\le(2H)^k}b_n\chi(n)n^{-w}$,
where $b_n$ is independent of $w,\chi$ and $|b_n|\le d_{2k}(n)$ by $|a(n)|\le d_2(n)$.
Here $d_j$ is the $j$-fold divisor function. For each integer $D\ge1$ we claim
\begin{equation}\label{eq:rh-sieve}
 \sum_{\substack{\chi,w:\ D\mid d\\ |B_H(w,\chi)|\ge1/(2V)}} m_w
 \ll_k V^{C_k}\left(1+\frac{F^2}{D H^k}\right)H^{2kv}.
\end{equation}
For $D>F$ the sum is empty. Otherwise $D/F^2\le1/2$.
For distinct reduced fractions $a/d,a'/d'\in(0,1)$ with $D\mid d,d'$,
both $|ad'-a'd|$ and $dd'-|ad'-a'd|$ are positive multiples of $D$.
Thus the distance modulo one is at least $D/F^2$.
Gauss expansion and character orthogonality give the multiplicative
large sieve with cost $O_k(H^k+F^2/D)$ by the additive large sieve
\cite[Theorems 1 and 3]{ls}. More explicitly, for each $d$ the primitive
sum of squared moduli is bounded by $\varphi(d)/d$ times the sum over
the reduced additive frequencies of denominator $d$. Indeed for
$S(\xi)=\sum_n c_n\exp(2\pi i n\xi)$, the Gauss identity gives
\[
 \sum_{\chi\bmod d}^{*}\left|\sum_n c_n\chi(n)\right|^2
 =\frac1d\sum_{\chi\bmod d}^{*}
 \left|\sum_{a\bmod d}^{*}\overline{\chi(a)} S(a/d)\right|^2
 \le\frac{\varphi(d)}d\sum_{a\bmod d}^{*}|S(a/d)|^2 .
\]
Stars denote primitive characters or reduced residues, respectively.

To take the supremum over the zeros, use the unit square
$1-v\le\Real w\le2-v$, $t_0\le\Imag w\le t_0+1$. Throughout this square,
\[
 |B_H(w,\chi)|^k\le
 \left|\sum_{H^k<n\le(2H)^k} b_n\chi(n)n^{v-1}(n/H^k)^{1-v-w}\right|,
\]
since the right side is $H^{k(\Real w+v-1)}|B_H(w,\chi)|^k$.
Bound the squared supremum by Sobolev as in \eqref{eq:rh-means}.
Apply the large sieve at each fixed $w$ before integrating.
The first derivatives in the two real variables and the mixed
derivative of $(n/H^k)^{1-v-w}$ are $O_k(1)$ since $1<n/H^k\le2^k$.
Since $v<1/2$, the squared coefficient norm in each integral is
\[
 \ll_k H^{k(2v-2)}\sum_{n\le(2H)^k}d_{4k^2}(n)
 \ll_k V^{C_k}H^{k(2v-1)}.
\]
Here we used $d_{2k}^2\le d_{4k^2}$ and
$\sum_{n\le x}d_j(n)\ll_j x\log^{j-1}(2x)$.
For the first inequality, at each prime power $p^a$ every pair of weak
compositions of $a$ into $2k$ parts occurs as the row and column sums
of a nonnegative integer matrix. Its $4k^2$ entries sum to $a$.
Multiply by $H^k+F^2/D$ and then by $(2V)^{2k}$ to count characters
with a detection. Each has $O(V)$ zeros in the unit interval, including
multiplicities. Absorbing these powers of $V$ gives \eqref{eq:rh-sieve}.
For $D=1$ take $k=\lceil2\log F/\log H\rceil\le520$, since
$H\ge T^{.001}$ and $F\le T^{.260}$. Then $H^k\ge F^2$.
For $k=1$ we have $H\le ZV^2$, and otherwise
$H^k\le(H^{k-1})^2<F^4$. Summing over the $O(V)$ blocks gives
\eqref{eq:rh-rough}.

\head{The extra estimate for B}
In B, for $r\ge.10$, restricting the sum to admissible conductors gives
\begin{equation}\label{eq:rh-stronger}
 \sum_{\chi,w}m_w w_d\ll \exp(O(V/L))\max(Z^{2v},F^{4v}).
\end{equation}
Fix a detecting block $H$. Write $\sum_{\rm det}$ for the sum over
the admissible zeros detected by this block in the given conductor
and height intervals, with $0\le u\le v$ and with multiplicities.
For $H>F^2$, \eqref{eq:rh-sieve} with $k=D=1$ and $w_d\le1$ gives
$\sum_{\rm det}w_d\ll V^{O(1)}Z^{2v}$ since $H\le ZV^2$.

Suppose $H\le F^2$. Choose the same power for all conductors, writing
\[
 k=\left\lceil\frac{\log F}{\log H}\right\rceil,\qquad
 H^k=F^y,\qquad 1\le y\le2 .
\]
Indeed $H^k<FH$ if $H<F$, and otherwise $k=1$. Since
$H\ge T^{.001}$ and $F\le T^{.260}$, both $k$ and $2k$ are at most
$520$. With power $2k$ and $D=1$, \eqref{eq:rh-sieve} yields
\[
 \sum_{\rm det}1\ll V^{O(1)}F^{4vy},
\]
as $H^{2k}\ge F^2$. We use the smaller power $k$ to bound
$\sum_{\rm det}w_d^{2/y}$.

Order the prime factors of $d$, with multiplicity, by increasing
$-\log(3r_p)/\log p$, breaking ties by prime size. Let $D$ be the
shortest prefix product reaching $d^{1/y}$. This prefix exists since
$y\ge1$. The last prime has logarithm $O(L^2)$, so
\[
 d^{1/y}\le D\le d^{1/y}\e^{O(L^2)},\qquad
 DH^k\ge (F/2)^{1/y}F^y\ge F^2/2 .
\]
The average of the ordered ratios with weights $\log p$ is no larger
on the prefix than on the full list. Since $r_p\sqrt p\gg Y/L\to\infty$
and $3r_p\le1$, we have $0\le-\log w_d\le\tfrac12\log d$. Thus
\[
 -\log w_D\le \frac{\log D}{\log d}(-\log w_d)
 \le \frac{-\log w_d}{y}+O(L^2),\qquad
 w_d^{2/y}\le\e^{O(L^2)}w_D^2 .
\]
Apply this weight bound to the conductors assigned to $D$, then
enlarge the count to all detected zeros with $D\mid d$.
By \eqref{eq:rh-sieve} with power $k$ we obtain
\[
 \sum_{\rm det}w_d^{2/y}\ll V^{O(1)}\e^{O(L^2)}F^{2vy}\sum_D w_D^2
 \le \exp(O(V/L))F^{2vy},
\]
since the distinct divisors are cube-free and \eqref{eq:mass} gives
$\sum_D w_D^2\le\prod_{p\in\pp}(1+9r_p^2+81r_p^4)\le\exp(O(V/L))$.
For $y<2$, H\"older's inequality now gives
\[
 \sum_{\rm det}w_d
 \le\Big(\sum_{\rm det}w_d^{2/y}\Big)^{y/2}
     \Big(\sum_{\rm det}1\Big)^{1-y/2}
 \ll \exp(O(V/L))F^{(4y-y^2)v}.
\]
Here $4y-y^2=4-(2-y)^2\le4$. At $y=2$ the weighted estimate already
has the required exponent. Summing over the $O(V)$ detecting blocks
proves \eqref{eq:rh-stronger}.

\Needspace{8\baselineskip}\subsection{Summing the residues}
It remains to sum over $|\Imag w-\Imag z|\le T^{.01}$.
Use disjoint unit intervals $[t_0,t_0+1)$, $t_0\in\mathbb Z$, and
dyadic conductor blocks starting at $F=T^\theta$ and halving $F$
until $F<2$. The supremum of the decay factor in \eqref{eq:rh-each}
is $\ll_J(1+|t_0-\Imag z|)^{-J}$, summable uniformly in $z$ for $J>1$.
Partition $[0,U]$ at multiples of $1/V$ and at $.0005$, assigning each
endpoint to a single bin. Fix a bin with upper endpoint $v$, a conductor
block and a unit interval. In the following estimate both sums run over
the same arbitrary subset of distinct crossing pairs in this box.
By \eqref{eq:rh-each},
\[
 \frac{1}{T\bb}\sum_{\chi,w}|\text{term in \eqref{eq:rh-res}}|
 \ll_J \frac{V\,T^{(-1+\eta-.65r+o(1))v}}{(1+|t_0-\Imag z|)^J}
 \sum_{\chi,w}m_w w_d .
\]
Since $0\le v-u\le1/V$ and $\log d=rV+O(1)$, the replacements
cost a bounded factor with a uniform upper bound
for the $o(1)$. We may split a block at $d=\exp(L^3)$ and separate
the possible exceptional zero. There are $O(V^2)$ pairs of blocks
and bins and we need a total $o(V)$.

\head{A and the smaller conductors of B}
Bound the weighted sum on each nonempty subset by its largest weight
times $\sum_{\chi,w}m_w$, enlarging the latter sum to $0\le u\le v$.
By \eqref{eq:rh-rough}
the coefficient of $vV$ before the weight and powers of $V$ is at most
\[
 \begin{array}{ll}
 -1+.025-.65r+\max(.92(1+r),8r)+o(1)\le-.02368+o(1)
 &\text{in A},\\
 -1+.115-.65r+\max(.86,8r)+o(1)\le-.025+o(1)
 &\text{in B for } r\le.10 .
 \end{array}
\]
For every admissible $d$ we have $w_d\le d^{-1/(4L)}$.
Indeed for $\log p\le2L$ we have
$3r_p\le3/8<\e^{-1/2}\le p^{-1/(4L)}$. For $\log p>2L$ we have
$3r_p\ll Y/\sqrt p\le p^{-1/4}/\sqrt L$.
Thus $d>\exp(L^3)$ gives $w_d\le\e^{-L^2/4}$, which absorbs all these powers.

For $d\le\exp(L^3)$ and $|\Imag w|\ge10$, Khale's zero-free
region \cite[Theorem~1.1]{vk} gives $u\gg V^{-2/3}L^{-1/3}$,
since $d\ge3$ and $|\Imag w|\ll_M T$ in the remaining range.
For $|\Imag w|<10$ and $d\le\exp(L^3)$ the classical zero-free
region and Landau--Page \cite{page} give $u\gg L^{-3}$ with at most
one exception over all primitive characters in this range. The classical
region confines any exception to a simple real zero of a real character.
The two-character bound applies since $\log(d_1d_2)\le2L^3$.
For ordinary zeros in this range of conductors,
$vV\gg\min(V^{1/3}L^{-1/3},V/L^3)\gg L^2$, so the preceding negative
exponents absorb every fixed power of $V$. Sum the possible exceptional
zero directly in \eqref{eq:rh-each}. It occurs just once after grouping
and contributes $O(L)$ in units of $T\bb$, since
\[
 w_d\log(2d)\le \e^{-(\log d)/(4L)}\log(2d)
 \le \log 2+4L/\e .
\]

\head{B for $r>.10$}
If $v\le.0005$ use \eqref{eq:rh-rough}. The log height divided by $V$ of
the primes $t_p\le1.05$ in $d\mid q\mid k$ is at most
$.260(1-1/1.1)+o(1)<.025$ by Section~\ref{sec:short}. For $t_p>1.05$,
$3r_p\le p^{-.02}$ for large $T$ since $Y=\e^{\ell/2}$ and
$3r_p\ll Y/\sqrt p$.
Since $\log d\ge .10V-\log2$, these latter prime factors account
for at least $.075V-\log2$ in $\log d$. Hence $w_d\le T^{-.0014}$.
Since $8r\le2.08$, \eqref{eq:rh-rough} gives a weighted count
$\ll V^C T^{-.0014+2.08\,\cdot\,.0005}=V^C T^{-.00036}$.
Also $-1+\eta-.65r+o(1)<0$, so the residue bound adds no power of $T$.
For $v>.0005$ use \eqref{eq:rh-stronger}. The coefficient of $v\log T$ is at most
\[
 -1+.115-.65r+\max(.86,4r)+o(1)\le-.014+o(1).
\]
As $v>.0005$, the saving $.014vV>.000007V$ absorbs both $o(vV)$
and $O(V/L)$ in the logarithm. The ordinary residues therefore total
$o(T\bb)$ after summation over blocks, bins and heights. Including the
possible exception gives $O(T\bb L)=o(TV\bb)$, proving
Proposition~\ref{pr:rh}.\hfill$\square$

\section{Resonant first and second moments}\label{sec:second}
Fix a case of Theorem~\ref{th:main} and use the amplitude, parameter
range and weights from Section~\ref{sec:matrix}. In case G the
two moment formulas follow from Propositions~\ref{pr:mean} and
\ref{pr:second} with the saving \eqref{eq:saving}. In A and B
we use Proposition~\ref{pr:rh}. In each case the discrete error is
$o(TV\bb)$ for the two choices of $(z,\omega)$ in
Proposition~\ref{pr:rh}, both with $z\ne0$. We treat the origin by
analyticity. The continuous error is $o(T)$ for matrices dominated
by a fixed multiple of $b^0$.

\subsection{A fixed resonator on the microscopic scale}
Fix $W$ and all resonator parameters independently of $w$. On $|w|\le12$ put
\[
 G_T(w)=\frac{1}{XV\bb}\sum_\rho
 W(\gamma/T)\zeta(\rho+w/V)|R(\gamma)|^2,\qquad
 \Phi(w)=1-\int_0^1\e^{-vw}\dd v .
\]
The sum is finite and $|\gamma|\asymp T$ on its support, so $G_T$
is holomorphic in a neighbourhood of the closed disk. We claim that
\begin{equation}\label{eq:profile}
 G_T(w)=\Phi(w)+o(1)
 \qquad (|w|\le 12).
\end{equation}
Apply the discrete formula on the boundary circle with $z=w/V$ and
the fixed resonator. After division by $XV\bb$ the error is $o(1)$.
On that circle
\[
 \Z(1+z)=-1/z+O(1),\quad
 \zeta(1-z)=-1/z+O(1),\quad
 X^{-z}\widehat W_\lambda(1-z)=\e^{-w}+O(1/V).
\]
The last estimate uses the unit integral and uniformly compact support
of $W_\lambda$. After normalization the leading terms combine to give
\[
 \frac1{V\bb}\left[
 \left(\mathcal L+\Z(1+z)\right)\langle\one_{q=1}h^{-z}\rangle
 -\zeta(1-z)X^{-z}\widehat W_\lambda(1-z)\langle q^zP_z(q)\rangle
 \right].
\]
The remaining terms are $o(1)$ by \eqref{eq:smallterms}.
The product estimates thus give
$G_T(w)=1-(1-\e^{-w})/w+o(1)$ on the circle.
The maximum principle yields \eqref{eq:profile}. We apply it to
$G_T-\Phi$ itself, so no analyticity of $W_{\Imag z/T}$ in $z$ is needed.

Both functions vanish at zero. Applying the maximum principle to
$(G_T-\Phi)/w$ with the removable value at zero gives
\[
 G_T(iu)=\Phi(iu)+o(|u|)\qquad(0<|u|\le 10).
\]
Now $\Phi'(0)=1/2$, and $\Real\Phi(iu)=1-\sin(u)/u>0$ for real $u\ne0$.
It follows by continuity at zero of $\Phi(iu)/u$ after removing the
singularity that $|G_T(iu)|\gg\min(1,|u|)$ for $0<|u|\le10$.
By Cauchy's formula, for each fixed $j\ge1$,
\[
 G_T^{(j)}(iu)=(-1)^{j+1}\int_0^1 v^j\e^{-iuv}\dd v+o(1)
 \qquad (|u|\le 10).
\]
The integral never vanishes. At $u=0$ it equals $1/(j+1)$, and for
$u\ne0$ a zero would, by integration by parts, imply
$\e^{-iu}=j\int_0^1 v^{j-1}\e^{-iuv}\dd v$, contrary to strict triangle
inequality. Its modulus thus has a positive minimum on the compact
interval. In particular the fixed weight gives
\[
 \sum_\rho W(\gamma/T)\zeta^{(j)}(\rho)|R(\gamma)|^2
 =\left(\frac{(-1)^{j+1}}{j+1}+o(1)\right)XV^{j+1}\bb .
\]

\subsection{Moving the resonator with the shift}
Take $V|\delta|\ge10$ in the chosen range. For $z=i\delta$ and the
shifted weight $|R(\gamma+\delta)|^2$, the first moment estimate
specified above and \eqref{eq:smallterms} give, uniformly,
\begin{multline*}
 \frac1X\sum_\rho W(\gamma/T)\zeta(\rho+z)|R(\gamma+\delta)|^2
 =\left(\mathcal L+\Z(1+z)\right)\langle\one_{q=1}\rangle\\
 -\zeta(1-z)X^{-z}\widehat W_\lambda(1-z)\langle h^zP_z(q)\rangle+o(V\bb).
\end{multline*}
For $0<|\delta|\le1$ the two polar functions are each at most
$1/|\delta|+O(1)$ in modulus, and $|\widehat W_\lambda(1-i\delta)|\le1$.
For $1\le|\delta|\le MT$ one has
$(\zeta'/\zeta)(1+i\delta)=o(V)$ uniformly. To see this for
$|\delta|\ge2$, take $\log\zeta$ on the disk about $2+i\delta$ of
radius $7/5$, which is free of zeros and poles by RH.
Polynomial growth and Borel--Carath\'eodory bound its modulus by
$O(V)$ on radius $4/3$. On radius $1/2$ the Euler series gives $O(1)$.
Three circles at radius $7/6$ and Cauchy's estimate at $1+i\delta$
give $o(V)$, since the exponent of $V$ is $\log(7/3)/\log(8/3)<1$.
The remaining compact range is immediate. Also
$\zeta(1-i\delta)\widehat W_\lambda(1-i\delta)=O(1)$ for $|\delta|\ge1$
by polynomial growth and rapid Mellin decay. By \eqref{eq:Cbig} the
modulus of the displayed left-hand side is at least $(1-2/10-o(1))V\bb$.

\subsection{The lower bound used for counting}\label{sec:target}
We sum with multiplicity and put $\sw a_\gamma=\sum_\rho W(\gamma/T)a_\gamma$.
In the chosen shift range let
\[
 Z_\gamma=\begin{cases}
 |\zeta(\rho+i\delta)|/\min\{1,V|\delta|\}&(\delta\ne0),\\
 |\zeta'(\rho)|/V&(\delta=0),
 \end{cases}
 \qquad
 \tau=\begin{cases}\delta&(V|\delta|\ge10),\\0&(V|\delta|<10).\end{cases}
\]
For the weights chosen in Section~\ref{sec:smoothed} the preceding
estimates and the triangle inequality yield
\begin{equation}\label{eq:first}
 \sw Z_\gamma |R(\gamma+\tau)|^2\gg TV\bb .
\end{equation}
At $\delta=0$ this follows from $G_T'(0)=1/2+o(1)$.
The estimates are uniform in the shifts and in the parameter ranges
of Section~\ref{sec:matrix}.

\subsection{A sampling estimate}
We first record the mean square that will be used at two different
heights of rational frequencies.
\begin{lemma}\label{le:sampling}
Let $P(t)=\sum_{x\in\ff}v_x x^{-it}$ with $\ff$ a finite set of distinct
positive reduced fractions having numerator and denominator at most
$J\ge1$. If $J^2\le T^{1-\sigma}$ for fixed $\sigma>0$, then
\begin{equation}\label{eq:sampling}
 \sum_\gamma^W |P(\gamma+\tau)|^2\ll_{\sigma,W}TV^2\sum_{x\in\ff}|v_x|^2
 \qquad(\tau\in\mathbb R).
\end{equation}
\end{lemma}
\begin{proof}
We may suppose $\ff\ne\varnothing$. For distinct $x,y\in\ff$,
$x/y$ is a quotient of two distinct positive integers at most $J^2$.
Integrating $1/t$ between them gives $|\log x-\log y|\ge J^{-2}$.
On any interval $I$ of length at most $3T$, expanding the square and
applying the arithmetic-geometric mean inequality gives
\[
 \int_I |P(t)|^2\dd t\ll (T+J^2\log(2|\ff|))\sum_x|v_x|^2
 \ll_\sigma T\sum_x|v_x|^2 .
\]
Indeed, after ordering the frequencies the terms $m$ places apart
have an integral bounded by $2J^2/m$ before multiplication by their
coefficients, and $|\ff|\le J^2$. For $P'$ the same estimate loses
at most a factor $O(V^2)$ since $|\log x|\le\log J\le V$.
Cover $[T+\tau,2T+\tau]$ by consecutive unit intervals $I$ with
disjoint interiors and total length at most $T+2$. On each use
$\sup_I|P|^2\le\int_I |P|^2+2\int_I |PP'|$. There are $O(V)$
ordinates in $I-\tau$ with multiplicity. Summing and applying
Cauchy--Schwarz to the cross term gives
$O_W(V(T+TV)\sum_x|v_x|^2)$, proving \eqref{eq:sampling}.
\end{proof}

In particular, taking $J=K$ in \eqref{eq:sampling} gives
\begin{equation}\label{eq:den}
 \sum_\gamma^W |R(\gamma+\tau)|^2\ll TV^2\ddc .
\end{equation}

\subsection{The continuous bound}
In each of the three cases put
$\R(t)=|R(t)|^2+V^{-2}|R'(t)|^2$. We claim, uniformly in
$y\in\mathbb R$, that
\begin{equation}\label{eq:cont}
 \int_{\mathbb R} W_+(t/T)|\zeta(\tfrac12+it)|^2\R(t+y)\dd t
 \ll TV\bb^2/\ddc .
\end{equation}
Expand each summand of $\R(t+y)$ separately in the twists
$(m/k)^{it}$. Translation contributes a phase and differentiation
of a term of $R$ costs at most $\log K\le V$ in modulus. Thus each
matrix is dominated by $b^0_{km}$. Use \eqref{eq:continuous}
with $W_+$ from Section~\ref{sec:matrix}. The support interval
$[1/16,M+5]$ gives the central range $[1/32,2(M+5)]$ in the
stationary phase calculation. The errors are $o(T)$ by
\eqref{eq:saving} in G and Proposition~\ref{pr:rh} in A and B.
The logarithmic factor in \eqref{eq:continuous} is $O_M(V)$.
The bound follows since
\begin{equation}\label{eq:prod}
 \sum_{k,m}\frac{b^0_{km}}{\sqrt{hq}}
 \le\prod_p(D_p^*+4u_p+2u_p^2)\le\bb^2/\ddc .
\end{equation}
The first inequality drops the restrictions in the local table of
Section~\ref{sec:products}. For the second use
$(D_p^*+2u_p+u_p^2)^2/D_p^*=D_p^*+4u_p+2u_p^2+(2u_p+u_p^2)^2/D_p^*$.

\Needspace{10\baselineskip}
\subsection{Transfer to the samples at zeros}
Let $A_\gamma=V^{-2}\sup_{|u|\le1/V}|\zeta''(\rho+iu)|$.
\begin{lemma}\label{le:mix}
Fix a case of Theorem~\ref{th:main} with the parameters of
Section~\ref{sec:matrix}. For $Z_\gamma$ from Section~\ref{sec:target},
$W$ chosen as in Section~\ref{sec:smoothed} and every real $\tau$,
\begin{equation}\label{eq:second}
 \sw(Z_\gamma^2+A_\gamma^2)|R(\gamma+\tau)|^2\ll TV^3\bb^2/\ddc.
\end{equation}
\end{lemma}
\begin{proof}
First extend \eqref{eq:cont} to a thin strip. Write
$I=[T/5,(M+3)T]$. Uniformly for $|\sigma-1/2|\le4/V$,
\begin{equation}\label{eq:strip}
 \int_{I\cup(-I)}|\zeta(\sigma+it)|^2\R(t+y)\dd t
 \ll TV\bb^2/\ddc \qquad(y\in\mathbb R).
\end{equation}
Indeed, put
\[
 f_T(s)=\zeta(s)\frac{s-1}{s+1}\left(\frac{T}{T+s}\right)^2.
\]
The pole is removable and $f_T$ tends uniformly to zero at infinity
in $\Real s\ge1/2$ for fixed $T$, by convexity in a bounded strip
and absolute convergence to the right. Its squared boundary integral
is $\ll TV^2$ by the classical second moment \cite[Ch.~7]{titch}
and dyadic summation. For $a=\sigma-1/2>0$, the Poisson integral
of the squared boundary values with kernel $a/(\pi(a^2+d^2))$
majorizes $|f_T|^2$. This follows also by the subharmonic maximum
principle on expanding half-disks.
On the boundary, $|f_T(1/2+it)|\le|\zeta(1/2+it)|$.
For $t\in I$ and $|d|\le T/16$, one has $t-d\in[T/8,(M+4)T]$.
Change variables to $t-d$, use \eqref{eq:cont} with translation
$y+d$, and integrate against the kernel of mass one. For $|d|>T/16$
the kernel is $\ll1/(VT^2)$. The interval estimates for $R,R'$ in the
proof of Lemma~\ref{le:sampling}, applied on $O_M(1)$ intervals, give
$\int_I\R(t+y)\dd t\ll_M T\ddc$. The resulting bound is
\[
 \text{tail}\ll_M (VT^2)^{-1}(TV^2)(T\ddc)=V\ddc\le TV\bb^2/\ddc .
\]
Both auxiliary factors are bounded below in modulus on the strip at
these heights. On $\sigma=1/2$ use \eqref{eq:cont} directly.
The functional equation and conjugation give the
bound to the left since the gamma factor has bounded modulus there.
For $-I$ use conjugation and $\R(-t+y)=\R(t-y)$.

Restrict to $W(\gamma/T)>0$. For $Z_\gamma^2$ take $\nu=\delta$,
and for $A_\gamma^2$ take $\nu=0$. In either case the disk below
avoids the pole by \eqref{eq:support}, and the quantity is at most
a constant times
\[
 V^2\iint_{|s-\rho-i\nu|\le4/V}|\zeta(s)|^2\dA(s).
\]
Indeed, throughout the disk of radius $1/V$ about $\rho+i\nu$ this
bounds the squared moduli of $\zeta$, $\zeta'/V$ and $\zeta''/V^2$
by Cauchy's estimate and the disk mean inequality, each with radius
$1/V$. At $\delta=0$ use $\zeta'/V$ directly. For $0<V|\delta|<1$
integrate $\zeta'$ on the segment from $\rho$ to $\rho+i\delta$,
which lies in this disk.
Also, by the fundamental theorem of calculus and Cauchy--Schwarz,
\[
 |R(\gamma+\tau)|^2\ll V\int_{|v-\gamma-\tau|\le1/V}\R(v)\dd v .
\]
On multiplying these bounds put $s=\sigma+it$ and $y=v-t$.
Then $|y-\tau+\nu|\le 5/V$. By \eqref{eq:support}, $t\in I\cup(-I)$
for both choices of $\nu$ when $T$ is large. For fixed $t$,
$|t-\nu-\gamma|\le4/V$ allows $O(V)$ ordinates with multiplicity.
Together with the factors $V^2$ and $V$ above, this gives
\begin{align*}
 &\sw (Z_\gamma^2+A_\gamma^2)|R(\gamma+\tau)|^2\\
 &\quad\ll V^4\!\sum_{\nu\in\{0,\delta\}}
 \int_{|\sigma-1/2|\le4/V}\int_{|y-\tau+\nu|\le5/V}
 \int_{I\cup(-I)}|\zeta(\sigma+it)|^2\R(t+y)\dd t\dd y\dd\sigma\\
 &\quad\ll V^4\cdot V^{-2}\cdot TV\bb^2/\ddc=TV^3\bb^2/\ddc
\end{align*}
by \eqref{eq:strip}. When $\delta=0$ one disk bounds both terms.
\end{proof}
\head{Why the mixed estimate matters}
For a set $E$ of samples, Cauchy--Schwarz bounds its contribution to
\eqref{eq:first} by
$(TV^3\bb^2/\ddc)^{1/2}(\sw\one_E|R(\gamma+\tau)|^2)^{1/2}$
up to a constant. Thus samples of total weighted resonator mass
$o(T\ddc/V)$ contribute $o(TV\bb)$. We apply this to the exceptional
set in the next section. Small values of $Z_\gamma$ will be bounded directly.

\section{Bounding the resonator at the retained samples}\label{sec:good}
For $x_p=p^{-it}$ set $S_i(t)=\sum_{p\in\pp_i}r_px_p$,
$U_i(t)=\sum_{p\in\pp_i}r_p^2x_p^2$ and $m_i=\sum_{p\in\pp_i}r_p^4$.
Call $t$ good if in every interval
\[
 |S_i(t)|\le(2+1/L)\Sigma_i,\qquad
 |U_i(t)|\le m_i+\Sigma_i/L .
\]
\begin{lemma}\label{le:good}
For a constant $c_2>0$ and uniformly in $\tau\in\mathbb R$, one has
\begin{align}
 |R(t)|^2&\le \exp(6\Sigma+O(V/L^2))\qquad(t\ \text{good}),\label{eq:good}\\
 \sw\one_{\{\gamma+\tau\ \mathrm{not\ good}\}}|R(\gamma+\tau)|^2
 &\ll T\ddc\exp(-c_2 V/L^9).\label{eq:bad}
\end{align}
\end{lemma}
\begin{proof}
For each interval form the polynomial
$\prod_{p\in\pp_i}(1+r_p(zx_p+w\bar x_p))$. Retain only terms of degree
at most $N_i$ in each variable and set $z=w=1$. Multiplying the results
over the intervals gives $R(t)$ by coprimality and the caps.
Before truncation, on $|z|=|w|=1$ every factor differs from $1$ by at
most $2r_p\le1/4$. Expanding the logarithm of each factor, we find
that the logarithm of the modulus of the full product for interval $i$ is
\[
 \Real\!\left(zS_i+w\bar S_i-zw\Sigma_i
    -\tfrac12(z^2U_i+w^2\bar U_i)\right)+O\Big(\sum_{p\in\pp_i}r_p^3\Big).
\]
Since $2\Real(zw)=|z+\bar w|^2-2$, at a good point we have
\begin{align*}
 \Real(zS_i+w\bar S_i-zw\Sigma_i)
 &\le |z+\bar w|\,|S_i|+(1-\tfrac12|z+\bar w|^2)\Sigma_i\\
 &\le \big(3-\tfrac12(2-|z+\bar w|)^2+2/L\big)\Sigma_i
 \le (3+2/L)\Sigma_i .
\end{align*}
Cauchy's formula bounds each retained coefficient by the maximum
modulus of that full product on the torus. There are at most $(N_i+1)^2$
coefficients per interval. The total logarithmic cost of these counts
is $O(L^3)=o(V/L^2)$, and the combined
contribution of $m_i$, $\Sigma_i/L$ and the cubic remainders is
$O(V/L^2)$ by \eqref{eq:mass}.
Squaring proves \eqref{eq:good}.

\head{The exceptional mass}
For $P=S_i$ or $U_i$ take $k=\lfloor\Sigma_i/L^3\rfloor$.
By \eqref{eq:mass}, $V/L^8\ll k\ll V/L^4$ uniformly in $i$.
For every frequency of $RP^k$ the reduced numerator and denominator
are bounded by $J=K(\max\pp_i)^{2k}$. Hence
\[
 \log J^2\le0.74V+O(kL^2)\le0.74V+O(V/L^2)<0.8V
\]
for all sufficiently large $T$. Apply Lemma~\ref{le:sampling} to
$RP^k$ at $\gamma+\tau$ with $\sigma=1/5$. Replace $x_p$ by a separate
unit-circle variable $X_p$ for each prime. By unique factorization and
Parseval, the squared coefficient norm after grouping equal frequencies
is $\|RP^k\|_2^2$ on the product of circles with Haar probability.
Thus the sampling bound is $O(TV^2\|RP^k\|_2^2)$.

The translation is in the sampling points. All coefficients of the
unshifted Laurent polynomials are nonnegative. Removing the caps from
$R$ can only increase each coefficient, also after multiplication by
$P^k$. Apply this comparison only to the norm, after sampling. We get
\[
 \|RP^k\|_2^2\le
 \Big\|P^k\prod_p(1+2r_p\Real X_p)\Big\|_2^2
 =\ddc\,\E_*|P|^{2k}.
\]
Under $\E_*$ the independent
$X_p$ have densities $(1+2r_p\Real X_p)^2/D_p^*$ relative to uniform
measure. Thus $\E_*X_p=2r_p/D_p^*$ and
$\E_*X_p^2=r_p^2/D_p^*$. In particular
\[
 |\E_* S_i|\le2\Sigma_i,\qquad |\E_* U_i|\le m_i .
\]
Retaining $m_i$ matters because the individual weights need not tend to zero.

The $L^{2k}$ norm of $P-\E_*P$ is $O(\sqrt{k\Sigma_i})$ in either case.
Indeed, let $D$ be the centered real or imaginary part of the
summand at $p$. Then $|D|\le2r_p$ since $r_p^2\le r_p$.
Bounding $\e^{sx}$ by its chord on $[-2r_p,2r_p]$ and using
$\E_*D=0$ gives
\[
 \E_*\e^{sD}\le\cosh(2sr_p)\le\e^{2s^2r_p^2}\qquad(s\in\mathbb R).
\]
Independence and $\sum_{p\in\pp_i}r_p^2=\Sigma_i$ therefore bound
the exponential moment of either centered component by
$\exp(2s^2\Sigma_i)$. Optimizing for both signs with threshold $u/\sqrt2$ gives
$\Pr_*(|P-\E_*P|>u)\le4\exp(-u^2/(16\Sigma_i))$.
Integration against $2ku^{2k-1}$ bounds the moment by
$4(16\Sigma_i)^k k!$.
\par\smallskip\Needspace{9\baselineskip}
By the triangle inequality the $L^{2k}$ norm of $P$ is below its respective threshold by at least
$\Sigma_i/(2L)$, since $\sqrt{k\Sigma_i}\le\Sigma_i/L^{3/2}$.
In particular, if $B_i$ denotes the relevant threshold, then $B_i\le
3\Sigma_i$. Markov's inequality and the sampled norm bound give
\[
 \sw\one_{\{|P(\gamma+\tau)|>B_i\}}|R(\gamma+\tau)|^2
 \ll TV^2\ddc\,\frac{\E_*|P|^{2k}}{B_i^{2k}}
 \le TV^2\ddc\left(1-\frac1{6L}\right)^{2k}.
\]
Finally $L^2V^2\exp(-k/(3L))\le\exp(-c_2V/L^9)$ for some $c_2>0$
since $k\gg V/L^8$. Sum over the $O(L^2)$ tests to get \eqref{eq:bad}.
\end{proof}

\section{Simultaneous values and derivatives}\label{sec:count}
\subsection{A pointwise comparison under RH}
\begin{lemma}\label{le:der}
Suppose RH holds. Let $s_0=1/2+it$ with $T/4\le |t|\le(M+2)T$, and put
\[
 H(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2),\qquad
 \beta=\frac{H'}{H}(s_0),\qquad a=\Real\beta.
\]
There is a constant $c_M>0$ depending only on $M$ such that for all sufficiently
large $T$ and $1\le j\le c_M\sqrt T\,V$,
\begin{equation}\label{eq:der}
 |\zeta^{(j)}(s_0)|\ge\tfrac12
 \max\{a^j|\zeta(s_0)|,a^{j-1}|\zeta'(s_0)|\},\qquad
 a=\tfrac12\log(|t|/(2\pi))+O(T^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
Write $\xi=H\zeta$. The alternating series
$\sum_{n\ge1}(-1)^{n-1}n^{-1/2}=(1-\sqrt2)\zeta(1/2)$ is positive,
so $\xi(1/2)\ne0$. Pairing zeros in the order-one Hadamard product
under RH gives, locally uniformly,
\[
 \xi(\tfrac12+w)=\xi(\tfrac12)\prod_{\gamma>0}(1+w^2/\gamma^2)
\]
with multiplicity. Indeed $\sum_{\gamma>0}\gamma^{-2}<\infty$ and
evenness removes the linear exponential. See \cite[\S2]{CC} for the
factorization. Stirling's formula \cite{DLMF} gives the estimate for $a$,
which is positive for large $T$.

We adapt the half-plane argument of \cite[Lemma~6.1]{dz} to the complex
constant $\beta$. If a nonzero polynomial $P$ has all its zeros in
$\Real s\ge1/2$, summing over its roots gives $\Real(P'/P)\le0$ for
$\Real s\le1/2$ wherever $P\ne0$. Thus $(\partial_s-\beta)P$ has no
zeros in $\Real s<1/2$ and its modulus on the boundary is at least
$a|P|$, including at roots of $P$. Iterate on the finite partial products
for $\xi(s)$ above, with $w=s-1/2$. Local uniform convergence gives
convergence of each derivative. Taking the limit with $T,j,\beta$ fixed
yields, for every finite $j$,
\[
 Q_j=\frac{[(\partial_s-\beta)^j\xi(s)]_{s=s_0}}{H(s_0)},\qquad
 |Q_{j+1}|\ge a|Q_j|,\qquad Q_0=\zeta(s_0),\quad Q_1=\zeta'(s_0).
\]
For $|w|\le\sqrt T$ one has $(\log H)''(s_0+w)=O(T^{-1})$ by the
uniform Stirling expansion on $|w|\le2\sqrt T$ and Cauchy's formula
for its analytic remainder. The disk avoids the zeros and poles of
$H$. For $G(w)=\e^{\beta w}H(s_0)/H(s_0+w)$, choose $\log G(0)=0$.
Then
\[
 \log G(w)=-w^2\int_0^1(1-u)(\log H)''(s_0+uw)\dd u=O(|w|^2/T).
\]
Thus $G(0)=1$, $G'(0)=0$ and $G$ is bounded on $|w|\le\sqrt T$.
Use Cauchy's estimate for $G$ and expand
$\e^{-\beta w}\xi(s_0+w)/H(s_0)$ at $w=0$ with $\beta$ fixed. This gives
\[
 \frac{|G^{(k)}(0)|}{k!}\le C T^{-k/2},\qquad
 \zeta(s_0+w)=G(w)\sum_{m\ge0}Q_m\frac{w^m}{m!}.
\]
The bound is uniform in $k$. Since $G'(0)=0$, comparison of coefficients using
$|Q_{j-k}|\le a^{-k}|Q_j|$ and $j!/(j-k)!\le j^k$ gives
\[
 |\zeta^{(j)}(s_0)-Q_j|
 \le C|Q_j|\sum_{k=2}^j\left(\frac{j}{a\sqrt T}\right)^k
 \le\tfrac12|Q_j|
\]
for sufficiently small $c_M$, since $a\ge V/3$ and
$j/(a\sqrt T)\le3c_M$. This proves \eqref{eq:der}.
\end{proof}

\subsection{Counting at a variable level}\label{sec:proof}
Fix a row of Theorem~\ref{th:main}. The estimates are uniform for
$\alpha$ as in Section~\ref{sec:matrix}. Use $Z_\gamma,\tau$ from
Section~\ref{sec:target} for $|\delta|>V^{-3}$. For $|\delta|\le V^{-3}$
use the weight at zero, $\tau=0$, and in this section take
\[
 Z_\gamma=\max\!\left\{0,\frac{|\zeta'(\rho)|}{V}-\frac{A_\gamma}{V^2}\right\}.
\]
For $|u|\le|\delta|$ the fundamental theorem of calculus gives
$|\zeta'(\rho+iu)-\zeta'(\rho)|\le |u|V^2 A_\gamma$.
Dividing by $V$ gives a loss at most $V|\delta| A_\gamma$.
Integrating once more and using $\zeta(\rho)=0$ gives a loss at most
$V|\delta| A_\gamma/2$ for the normalized difference quotient.
Both losses are at most $A_\gamma/V^2$, so
\[
 \frac{|\zeta'(\rho+i\delta)|}{V}\ge Z_\gamma,\qquad
 \frac{|\zeta(\rho+i\delta)|}{V|\delta|}\ge Z_\gamma\quad(\delta\ne0).
\]
The second moment
\eqref{eq:second} at zero can only decrease. By Cauchy--Schwarz,
\eqref{eq:den} and \eqref{eq:second},
$\sw A_\gamma|R(\gamma)|^2\ll TV^{5/2}\bb$, so the first moment at
zero loses at most $O(TV^{1/2}\bb)$. Thus \eqref{eq:first} still holds,
with the same samples, weights and target throughout this interval.

The contribution from samples with $\gamma+\tau$ not good is
\[
 O\!\left(TV^{3/2}\bb\exp(-c_2V/(2L^9))\right)=o(TV\bb)
\]
by Cauchy--Schwarz, \eqref{eq:second} and \eqref{eq:bad}.
Those with $Z_\gamma<\bb/(V^2\ddc)$ cost $O(T\bb)$ by \eqref{eq:den}.
Let $E$ consist of the remaining distinct ordinates with $W(\gamma/T)>0$.
Cauchy--Schwarz and \eqref{eq:second} give
\[
 T^2V^2\bb^2
 \ll \left(\sw\one_E Z_\gamma |R(\gamma+\tau)|^2\right)^2
 \ll \frac{TV^3\bb^2}{\ddc}\sw\one_E |R(\gamma+\tau)|^2 .
\]
Using \eqref{eq:good} and the multiplicity bound $O(V)$, we obtain
\[
 T\ddc/V\ll\sw\one_E|R(\gamma+\tau)|^2
 \ll V|E|\exp(6\Sigma+O(V/L^2)).
\]
Since $\log\ddc=2\Sigma+O(V/L^2)$ this yields
by \eqref{eq:sharp}
\begin{equation}\label{eq:count}
 \log(T/|E|)\le4\Sigma+O(V/L^2)=4\vartheta^2\kappa_\alpha V/\ell+O(V/L^2).
\end{equation}
Each selected ordinate satisfies
\[
 Z_\gamma\ge\bb/(V^2\ddc)\ge\exp(\vartheta C_\alpha\sqrt{V/\ell}-O(Y/L)),
\]
since $L=o(Y/L)$. This proves the value bound for $\delta\ne0$.
For $|\delta|\le V^{-3}$ all selected zeros are simple since
$Z_\gamma>0$ forces $\zeta'(\rho)\ne0$.

At $t=\gamma+\delta$ apply Lemma~\ref{le:der}, using \eqref{eq:support}.
For $|\delta|\le V^{-3}$ the derivative term gives a factor $V/a\ge1$
for large $T$. Elsewhere the value term gives
$\min\{1,V|\delta|\}\ge V^{-2}$. Thus
$|\zeta^{(j)}(\rho+i\delta)|\ge a^j Z_\gamma/(2V^2)$
for $1\le j\le c_M\sqrt T\,V$. Since $a=V/2+O_M(1)$, replacing
$a^j$ by $V^j$ costs $O_M(j)$ in the exponent. Hence
\begin{equation}\label{eq:strong}
 |\zeta^{(j)}(\rho+i\delta)|\ge
 \exp\!\left(\vartheta C_\alpha\sqrt{V/\ell}-O(Y/L)\right)
 \begin{cases}
  \min\{1,V|\delta|\},&j=0,\\
  V^j,&1\le j\le Y/L .
 \end{cases}
\end{equation}
For larger orders retain the main term of $a$. By \eqref{eq:der}
the relative error in $a$ is $O_M(1/(TV))$, so the factor on raising
to the $j$th power is $1+O_M(j/(TV))$ uniformly, since $j/(TV)\ll_M T^{-1/2}$.
The loss $\log(2V^2)=O(L)$ is $o(Y/L)$. On the same set,
\begin{equation}\label{eq:long}
 |\zeta^{(j)}(\rho+i\delta)|\ge
 \left(\tfrac12\log\frac{|t|}{2\pi}\right)^j
 \exp\!\left(\vartheta C_\alpha\sqrt{V/\ell}-O(Y/L)\right)
 \quad(1\le j\le c_M\sqrt T\,V).
\end{equation}

\subsection{The endpoint and the prescribed level}\label{sec:exact}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix one of the three cases. In G we use the compact interval $[0,1]$
for $\alpha$. Substituting $I_3(0)=\log2-1/2$ in the derivatives of
Section~\ref{sec:weights} gives
\[
 C'_0=0,\qquad -4\kappa'_0=\frac{6\log2-4}{(\log2)^2}>0 .
\]
Choose
\[
 \alpha=\frac{D+1}{-4\vartheta^2\kappa'_0\sqrt L}.
\]
For fixed $D$ this lies in $[0,L^{-1/3}]$ for all sufficiently large $T$.
Taylor expansion yields
\[
 C_\alpha=C_*+O_D(1/L),\qquad
 4\vartheta^2\kappa_\alpha L/\ell
 =\vartheta^2d_*-\frac{D+1}{\sqrt L}+O_D((\log L)/L).
\]
After scaling \eqref{eq:count} by $L/V$, the spare $1/\sqrt L$ absorbs
both the displayed remainder and the $O(1/L)$ error in the count.
This proves \eqref{eq:enhanced}. The quadratic loss in $C_\alpha$ costs
only $O_D(Y/L)$ in \eqref{eq:strong}, proving \eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:freq}]
Work in case G with $\vartheta=1$ and $\alpha\in[0,\alpha_b+1]$.
Setting $\alpha=\alpha_b$ in \eqref{eq:count}
and \eqref{eq:strong} gives \eqref{eq:precise}. For $b=C_*$,
Theorem~\ref{th:main} with $D=0$ gives \eqref{eq:freq} and
\eqref{eq:level}, since $(C_*/2)Y(\log L)/L$ dominates the
$O_M(Y/L)$ loss in the exponent.

Now suppose $b<C_*$. With the amplitude fixed, choose $\alpha$ near
$\alpha_b$ so that $C_\alpha-b\sqrt{\ell/L}$ is a sufficiently large
fixed multiple of $1/L$. This absorbs the uniform loss in
\eqref{eq:strong} and gives the required level. Since $C'_{\alpha_b}<0$,
local inversion and $(\log L)^2/L^2=o(1/L)$ give
\[
 \alpha-\alpha_b=-\frac{b}{2C'_{\alpha_b}}\frac{\log L}{L}
                    +O_{b,M}(1/L).
\]
Using $C_\alpha\kappa_\alpha'/C_\alpha'=1/\alpha+2\kappa_\alpha$,
Taylor expansion gives
\[
 4\kappa_\alpha L/\ell=d(b)-\frac{2}{\alpha_b}\frac{\log L}{L}
                          +O_{b,M}(1/L).
\]
The saving absorbs the remainder in \eqref{eq:count}, proving
\eqref{eq:freq}--\eqref{eq:level} for $b<C_*$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{th:long}]
For the first assertion use \eqref{eq:long} with the same $\alpha$
and set $E$ as in the proof of Theorem~\ref{th:main}.
For the second assertion, in G choose $0<\alpha<\alpha_b$ so close to
$\alpha_b$ that $4\kappa_\alpha<\Delta$. Then $C_\alpha>b$ and for the
set $E$ at this parameter \eqref{eq:count} gives, for large $T$,
\[
 \frac L V\log(T/|E|)\le4\kappa_\alpha L/\ell+O(1/L)<\Delta .
\]
For $j=0$ and $\delta\ne0$ use \eqref{eq:strong}.
Since $J(T)=o(Y)$, eventually $J(T)\le c_M\sqrt T\,V$.
For $1\le j\le J(T)$, replacing the power in \eqref{eq:long}
by $V^j$ costs $O_M(J(T))=o(Y)$ in the exponent. The margin
$(C_\alpha-b)Y$ absorbs this and the $O(Y/L)$ loss.
\end{proof}

\head{The example at level one}
Set $\alpha=137/20$. Direct integration gives
$I_1=\log((1+\alpha)/2)/(\alpha-1)$ and
$I_2=(I_1-1/(1+\alpha))/(\alpha-1)$. At this point
\[
 1.00026<C_\alpha<1.00027,\qquad
 0.33292<4\kappa_\alpha<0.33294<1/3 .
\]
These bounds follow by using the first 30 terms of
$\log x=2\sum_{j\ge0}r^{2j+1}/(2j+1)$ with
$x=157/40$, $r=(x-1)/(x+1)=117/197$, and remainder between zero
and $2r^{61}/(61(1-r^2))$. Since $C_{137/20}>1$ we have
$\alpha_1>137/20$, and strict decrease of $\kappa_\alpha$ gives
$d(1)<1/3$.

\section{A sharp inequality for rational frequencies}\label{sec:entropy}
In the discrete mean the term multiplied by $\mathcal L$ is supported
on integer ratios. Soundararajan \cite[Theorem~2.1]{sound} optimizes
this kernel on an integer interval. Its rational version occurs as
$J_1(x,y;1/2)$ in \cite[\S4.3]{dwwz}. Here we determine the first two
terms under a joint height and cardinality constraint, allowing two
different sets and arbitrary coefficients. This section is unconditional.

For $i=1,2$ let $\mathcal U_i\subset[1,K_i]\cap\mathbb N$ be nonempty.
Form the set of distinct reduced frequencies
\[
 \ff=\{a/b:a\in\mathcal U_1,\ b\in\mathcal U_2\}.
\]
For $v\ne0$ supported on $\ff$ put
\[
 \mathcal J(\ff,v)=
 \frac{1}{\|v\|_2^2}
 \bigg|\sum_{\substack{x,y\in\ff\\ y/x\in\mathbb N}}
           \frac{\overline{v_x}v_y}{\sqrt{y/x}}\bigg|.
\]
\begin{theorem}\label{pr:optimal}
With the supremum over all such sets and vectors subject to
$K_1K_2|\mathcal U_1|\,|\mathcal U_2|\le T$, one has
\[
 \log\sup\mathcal J(\ff,v)
   =C_*\sqrt{V/\ell}+O(Y/L)
   =C_*Y+\frac{C_*}{2}\frac{Y\log L}{L}+O(Y/L).
\]
\end{theorem}
\begin{proof}
Write $\ff_0$ for the original frequency set. Let $\ff$ consist of all
reduced fractions whose numerator divides some element of $\mathcal U_1$
and whose denominator divides some element of $\mathcal U_2$.
Then $\ff_0\subseteq\ff$. Since $K_i\le T$, \eqref{eq:div} gives
\[
 |\ff|\le|\mathcal U_1|\,|\mathcal U_2|\e^{O(V/L)},\qquad
 \log|\ff|\le V-\log(K_1K_2)+O(V/L).
\]

\medskip\noindent\textit{The shift matrices.}
For each prime occurring in these fractions let $(S_pv)_x=v_{px}$,
where $v_y=0$ for $y\notin\ff$. These partial shifts are contractions
and are strictly upper triangular when the fractions are ordered
increasingly. If $y/x$ is an integer, increasing the signed prime exponents
of $x$ towards those of $y$ in any order stays in $\ff$. Indeed the
reduced numerator of every intermediate fraction divides that of $y$
and the denominator divides that of $x$. Thus for distinct $p,q$,
$(S_pS_qv)_x=(S_qS_pv)_x=v_{pqx}$, including when $pqx\notin\ff$.
Expanding the commuting geometric series gives one term for each
integer ratio, by unique factorization. On the enlarged set $\ff$ the
matrix of the form inside the absolute value is therefore
\[
 \prod_p(I-p^{-1/2}S_p)^{-1}=\exp(B_*),\qquad
 B_*=\sum_p\sum_{d\ge1}\frac{S_p^d}{d\,p^{d/2}} .
\]
All power series terminate by strict upper triangularity.
For $v(t)=\exp(tB_*)v$ and $v\ne0$,
\[
 \frac{\mathrm d}{\mathrm dt}\log\|v(t)\|_2
 =\frac{\Real\langle v(t),B_*v(t)\rangle_2}{\|v(t)\|_2^2}
 \le\sup_{\|v\|_2=1}\Real\langle v,B_*v\rangle_2 .
\]
Integrating from $0$ to $1$ and taking the supremum over $v\ne0$
bounds $\log\|\exp(B_*)\|_{2\to2}$ by the right side.
The original matrix is the compression to $\ff_0$. Extending $v$ by
zero thus gives $\mathcal J(\ff_0,v)\le\|\exp(B_*)\|_{2\to2}$.
The terms with $d\ge2$ cost $O(\sum_{p\le T}p^{-1})=O(L)=O(Y/L)$.

\medskip\noindent\textit{Conditional entropy.}
Since $B_*$ has nonnegative entries, taking absolute values of
coordinates preserves the norm and can only increase the real part.
For a nonnegative unit vector give $x$ probability $v_x^2$. For a prime
$p$, let $u_j$ be the conditional probability of signed exponent $j$,
given all other exponents. Only fibres of positive mass are used.
Grouping fractions with identical exponents away from $p$ shows
\[
 \langle v,S_pv\rangle_2=\mathbb E\sum_{j\in\mathbb Z}\sqrt{u_ju_{j+1}} .
\]
In fact, conditional on the remaining exponents, the mass of the
corresponding fibre multiplies each square root of two conditional
probabilities. We have the two inequalities
\begin{align}
 \sum_p\mathbb E\sum_j |j|u_j\log p&\le\log(K_1K_2),\label{eq:height}\\
 \sum_p\mathbb E\left[-\sum_j u_j\log u_j\right]
 &\le-\sum_{x\in\ff}v_x^2\log v_x^2\le\log|\ff|.
 \label{eq:ent}
\end{align}
The first follows from the product of the reduced numerator and
denominator. For the second, take any ordering of the primes. Each
conditional entropy given all the other exponents is at most the
conditional entropy given only the preceding exponents. By the chain
rule the latter entropies sum to the entropy of the fraction, since its
signed prime exponents determine it uniquely. Use $0\log 0=0$.
Applying the size constraint gives
\[
 \sum_p\E\sum_j u_j(|j|\log p-\log u_j)\le V+O(V/L).
\]

\head{The cost of the linear terms}
Take $\lambda=\sqrt{\log2/(2V\ell)}$ and recall that $Y^2=\e^\ell$.
By Cauchy--Schwarz, $\sum_j\sqrt{u_ju_{j+1}}\le1$ on each fibre.
Thus the small primes cost at most $\sum_{p\le16Y^2}p^{-1/2}\ll Y/L$
by partial summation. For $p>16Y^2$ we have
$\lambda\sqrt p\log p\ge4\lambda Y\ell>2$ for large $T$, since
$4\lambda Y\ell\to4\sqrt{\log2/2}$.
The edges with neither endpoint at zero satisfy
$\sum_{j\ne-1,0}\sqrt{u_ju_{j+1}}\le\sum_{j\ne0}u_j$ by the
arithmetic-geometric mean inequality. After division by $\sqrt p$,
the share for $|j|\ge2$ is at most $\lambda |j|u_j\log p$.
To include the edges incident to zero, use $u_0\le1$.
For $u=u_1$ or $u_{-1}$, if $pu>16Y^2$, both $1/\sqrt{pu}$ and
$1/\sqrt p$ are at most $1/(4Y)$. Consequently
\[
 \sqrt{u/p}+u/\sqrt p\le u/(2Y)\le\lambda u\log p.
\]
If $pu\le16Y^2$, put
$A_p=2\log p-\ell-\log16-1/(\lambda\sqrt p)$.
Here $2\log p-\ell-\log16\ge\log p$ and
$1/(\lambda\sqrt p)\le(\log p)/2$.
Using $-\log u\ge\log p-\ell-\log16$ gives
\[
 \sqrt{u/p}+u/\sqrt p
 \le \lambda A_pu+u/\sqrt p+\frac1{4\lambda p A_p}
 \le\lambda u(\log p-\log u)+\frac1{4\lambda p A_p}.
\]
At $u=0$ use continuity. The two signs therefore contribute at most
$1/(2\lambda p A_p)$ beyond the available cost at this prime.
Taking conditional expectations and summing, we obtain for every unit vector
\[
 \Real\langle v,B_*v\rangle_2\le \lambda(V+O(V/L))+
 \frac1{2\lambda}\sum_{p>16Y^2}\frac1{pA_p}+O(Y/L).
\]
We have extended the nonnegative remainder to all primes above $16Y^2$.
Since $A_p\ge(\log p)/2$, partial summation using
$\pi(x)\ll x/\log x$ gives
\begin{align*}
 0\le\sum_{p>16Y^2}\frac1p\left(\frac1{A_p}-\frac1{2\log p-\ell}\right)
 &\ll \sum_{p>16Y^2}\frac{1+1/(\lambda\sqrt p)}{p\log^2p}\\
 &\ll \frac1{\ell^2}+\frac1{\lambda Y\ell^3}
 \ll L^{-2}.
\end{align*}
Extending the sum with denominator $p(2\log p-\ell)$ down to $Y^2$ costs $O(L^{-2})$.
By the prime number theorem with its classical remainder and partial
summation, followed by $t=\log x/\ell$,
\[
 \sum_{p>16Y^2}\frac1{p A_p}
 =\int_{Y^2}^\infty\frac{\dd x}{x\log x(2\log x-\ell)}+O(L^{-2})
 =\frac{I_1(0)}{\ell}+O(L^{-2}).
\]
Since $1/(\lambda L^2)\ll Y/L$ and $\mathcal J(\ff_0,v)\le\|\exp(B_*)\|_{2\to2}$,
the resulting upper bound for the logarithm of the supremum is
$\lambda V+(\log2)/(2\lambda\ell)+O(Y/L)=C_*\sqrt{V/\ell}+O(Y/L)$.

\head{Attainment to the stated precision}
Take $\alpha=0$ and $c=1-C/L$ in Section~\ref{sec:sparse}. Here
$C$ can be fixed using only \eqref{eq:budget}, since
$2\log(K|\ssset|)\le c^2V+O(V/L)\le V$ for sufficiently large $C$
and then sufficiently large $T$. Use $\mathcal U_1=\mathcal U_2=\ssset$
with $K_1=K_2=K$ and $v_{m/n}=r(m)r(n)$ in lowest terms. The caps are
preserved under division, so the frequencies are exactly those of $R$.
For $x=a/b$ and $y=a'/b'$ in lowest terms, Section~\ref{sec:matrix}
gives $y/x=ba'/(ab')=m/k=h/q$. The ratio is integral precisely when
$q=1$, in which case the weight is $1/\sqrt h$.
Thus the numerator of $\mathcal J$ is $\langle\one_{q=1}\rangle=\bb+o(\ddc)$ and its
denominator is $(1+o(1))\ddc$ by the unconditional completion in
Section~\ref{sec:products}. Equation~\eqref{eq:gain} gives the lower
bound $C_*\sqrt{V/\ell}-O(Y/L)$ for the logarithm.
\end{proof}

The matching upper bound applies to the integer-ratio form with the
stated size constraint. It gives no upper bound for the maximum of
$\zeta$ over the shifted ordinates. The full constant $C_*$ in the
analytic result uses GRH. The bounds in Section~\ref{sec:rh} require
shorter resonators and give the two smaller constants in cases A and B.

\section*{AI Declaration}
Section~\ref{sec:method} describes the use of AI tools in this work.
The authors take responsibility for the mathematical arguments,
results, references and final text.

\section*{Acknowledgements}
Z. Dong is supported by the National Natural Science Foundation of
China (Grant No.~1240011770).

\clearpage
\phantomsection

\Needspace{12\baselineskip}
\bigskip
\begin{samepage}
\noindent{\color{ink}\rule{\linewidth}{.35pt}}\par\smallskip
\begingroup\small\raggedright
\noindent\textbf{\color{ink}Zikang Dong}\par
\noindent School of Mathematical Sciences, Soochow University, Suzhou,
China\par
\noindent\href{mailto:zikangdong@gmail.com}{\nolinkurl{zikangdong@gmail.com}}\par
\medskip
\noindent\textbf{\color{ink}Shengbo Zhao}\par
\noindent School of Mathematical Sciences, Key Laboratory of Intelligent
Computing and Applications (Tongji University), Ministry of Education,
Tongji University, Shanghai 200092, China\par
\noindent\href{mailto:shengbozhao@hotmail.com}{\nolinkurl{shengbozhao@hotmail.com}}\par
\endgroup
\end{samepage}
\end{document}